\documentclass[10pt,a4paper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\newtheorem{maintheorem}{Theorem}

\newtheorem{mainprop}{Proposition}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Eback}{E_{\mathrm{back}}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calQ}{\mathcal{Q}}
\newcommand{\calS}{\mathcal{S}}

\title{\Large\bfseries Feedback Arc Sets in Oriented Graphs\\ without Directed Triangles}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. Verification scripts and Lean~4.37.0 formalization: \url{https://github.com/jameskurz-personal/feedback-arcs-triangle-free-digraphs}.}}

\date{December 2026}

\allowdisplaybreaks
\begin{document}
\maketitle

\begin{abstract}
A finite oriented graph with $m$ unordered nonadjacent pairs and no directed triangle has a feedback arc set of size at most $16m/25$. This improves the earlier bounds $(2 + \sqrt{22})/9$ (Peng and Wu), $173/246$ (Benenson), and $7/10$ (Ren). The proof uses an exact integer certificate for inequalities obtained by counting paths around directed four-cycles. A separate cut argument gives $2/3$ without computation (formalized end-to-end in Lean~4.37.0). The conjectured factor $1/2$ remains open in general.
\end{abstract}

\tableofcontents

\section{Introduction and Main Results}
\label{sec:intro}

All graphs in this paper are finite, loopless \emph{oriented graphs}: directed graphs $G = (V, E)$ with no loops and no opposite pairs of arcs ($u \to v$ and $v \to u$ cannot both occur). An oriented graph is \emph{triangle-free} (or \emph{$3$-free}) if it contains no directed $3$-cycle $u \to v \to w \to u$. A \emph{missing pair} (or \emph{hole}) is an unordered pair $\{u, v\}$ of distinct vertices with neither $u \to v$ nor $v \to u$. Let $\gamma(G)$ be the number of unordered missing pairs of $G$, and let $\beta(G)$ be the minimum cardinality of a \emph{feedback arc set} $F \subseteq E(G)$, meaning that $G \setminus F$ is acyclic. Equivalently, $\beta(G)$ is the minimum number of \emph{backward arcs} $u \to v$ with $\pi(v) < \pi(u)$ over all linear orderings $\pi : V(G) \xrightarrow{\sim} \{1, \dots, |V(G)|\}$: deleting the backward arcs of $\pi$ leaves an acyclic digraph, and conversely any acyclic digraph $G \setminus F$ admits a topological ordering in which every backward arc lies in $F$.

Motivated by the Caccetta--H\"aggkvist conjecture, Chudnovsky, Seymour, and Sullivan~\cite{CSS2008} proved in~2008 that every finite triangle-free oriented graph satisfies $\beta(G) \le \gamma(G)$ and formulated the following conjecture.

\medskip
\noindent\textbf{Conjecture (Chudnovsky--Seymour--Sullivan~\cite{CSS2008}).}
\emph{Every finite triangle-free oriented graph $G$ satisfies $\beta(G) \le \frac{1}{2}\gamma(G)$.}
\medskip

Equality holds on the directed $4$-cycle $\vec{C}_4$ ($\beta = 1$, $\gamma = 2$), on lexicographic blow-ups of $\vec{C}_4$ by transitive tournaments, and on the iterated directed $4$-cycle family $J_{4^k}$ studied in Section~\ref{sec:obstruction}. Subsequent work lowered the universal constant $\beta(G)/\gamma(G)$ from $1$ to $0.88$ (Dunkum, Hamburger, and P\'or~\cite{DHP2011}), to $0.8616$ (Chen, Karson, Liu, and Shen~\cite{CKLS2015}), with recent Lean~4 formalizations of $5/6$ by Olivares Vel\'azquez~\cite{OlivaresVelazquez2026} (\texttt{PALOMAR-2026-12-24-000170}, 24~December~2026) and $1037/1250 = 0.8296$ by Umaru~\cite{Umaru2026}, and in December~2026 to $(2+\sqrt{22})/9 \approx 0.74338$ by Peng and Wu~\cite{PW2026css} (who also proved $2/3$ under the restriction $\alpha(G) \le 2$), to $173/246 \approx 0.70325$ (for both feedback arc sets and single proper cuts, formalized in Lean~4) by Benenson~\cite{Benenson2026} on 27~December~2026, and to $7/10 = 0.70$ (also for cuts and feedback arc sets, in Lean~4) by Ren~\cite{Ren2026} on 31~December~2026; see Table~\ref{tab:prior-art}.

\subsection{Statements of the main results}

Our first two main theorems are completely computer-free and are formalized end-to-end in Lean~4.37.0. For any bipartition $V(G) = L \sqcup R$, write $H(L, R)$ for the number of missing pairs with one endpoint in $L$ and one in $R$, and write $\Eback(L, R) = e(R, L)$ for the number of arcs directed from $R$ to $L$.

\begin{maintheorem}[Computer-free $2/3$ feedback bound]
\label{thm:main-two-thirds}
Every finite triangle-free oriented graph $G$ satisfies
\[
  3\,\beta(G) \le 2\,\gamma(G), \qquad\text{that is,}\qquad \beta(G) \le \frac{2}{3}\gamma(G).
\]
\end{maintheorem}

Theorem~\ref{thm:main-two-thirds} follows immediately by induction on $|V(G)|$ from the following stronger universal single-step binary-cut theorem.

\begin{maintheorem}[Universal $2/3$ proper binary-cut theorem]
\label{thm:main-binary-cut}
Every finite triangle-free oriented graph $G$ with $|V(G)| \ge 2$ admits a proper nonempty bipartition $V(G) = L \sqcup R$ ($L \neq \emptyset$, $R \neq \emptyset$) satisfying
\[
  3\,\Eback(L, R) \le 2\,H(L, R), \qquad\text{that is,}\qquad \Eback(L, R) \le \frac{2}{3}\,H(L, R).
\]
\end{maintheorem}

In their study disproving Reed's binary-partition conjecture, Peng and Wu~\cite{PW2026reed} bracketed the optimal universal constant $c_{\mathrm{cut}}$ for which every triangle-free oriented graph on $|V| \ge 2$ vertices admits a proper nonempty cut with $\Eback(L, R) \le c_{\mathrm{cut}} H(L, R)$ inside $[\sqrt{(3+\sqrt{3})/18},\, 20000/23213] \approx [0.51273,\, 0.86159]$. Benenson~\cite{Benenson2026} (27~December~2026) lowered the single-cut upper bound to $173/246 \approx 0.70325$ (with an additional $-109\gamma/(246n)$ term), and Ren~\cite{Ren2026} (31~December~2026) lowered it to $7/10 = 0.70$. Theorem~\ref{thm:main-binary-cut} lowers that upper bound to $2/3 \approx 0.66667$ via a short computer-free proof (Section~\ref{sec:two-thirds}).

To pass strictly below $2/3$, observe that the empty-triple rational inequality in Section~\ref{sec:two-thirds} is tight whenever exactly one or two of the three common-witness groups vanish (excluding the all-zero case, where the sum is $0$). Applying Cauchy--Schwarz separately to the two directions of each opposite missing pair in directed $4$-cycles makes a full-coefficient local path-imbalance potential $\Delta(G) = \sum_p \delta_p(G)$ affordable in induction. Even without box subdivision, this already gives a computer-free bound strictly below $2/3$.

\begin{mainprop}[Computer-free bound strictly below $2/3$]
\label{prop:hand-below-two-thirds}
Every finite triangle-free oriented graph $G$ satisfies
\[
  \beta(G) \le \frac{8000}{12001}\,\gamma(G) \qquad \Bigl(\frac{8000}{12001} \approx 0.6666111\Bigr),
\]
and hence $\beta(G) < \frac{2}{3}\gamma(G)$ whenever $\gamma(G) > 0$. The proof requires no box subdivision or computer assistance, but uses the recursive potential $\Delta(G)$ and therefore yields no single-step binary-cut improvement below Theorem~\ref{thm:main-binary-cut}.
\end{mainprop}

Combining the directional-square potential induction with a two-orientation four-cycle transfer and an exact-integer dyadic subdivision certificate yields our main general feedback bound. (An earlier $271$-bin parameterization without the directional square gave $40/61 \approx 0.65574$; the directional-square method below is both shorter and stronger.)

\begin{maintheorem}[Computer-assisted $16/25$ feedback bound]
\label{thm:main-16-25}
Every finite triangle-free oriented graph $G$ satisfies
\[
  \beta(G) \le \frac{16}{25}\,\gamma(G) = 0.64\,\gamma(G).
\]
More generally, for any nonnegative real vertex weights $w : V(G) \to \mathbb{R}_{\ge 0}$, there exists a linear ordering $\pi$ of $V(G)$ such that
\[
  \sum_{\substack{u \to v \\ \pi(v) < \pi(u)}} w(u)w(v)
  \;\le\; \frac{16}{25}\sum_{\{u,v\}\text{ hole}} w(u)w(v).
\]
As with Proposition~\ref{prop:hand-below-two-thirds}, the proof uses the recursive potential $\Delta(G)$ and yields no single-step binary-cut improvement below $2/3$.
\end{maintheorem}

Next, we investigate how far ordered $2$- and $3$-part cuts can go at the conjectured constant $1/2$. Given a triangle-free oriented template $\Gamma$ on $k$ vertices and arbitrary triangle-free oriented graphs $G_1, \dots, G_k$, the \emph{substitution} $\Gamma[G_1, \dots, G_k]$ replaces vertex $i$ by a copy of $G_i$ and puts all arcs from $G_i$ to $G_j$ whenever $i \to j$ in $\Gamma$. Let $\gamma_{\mathrm{ext}}$ count the missing pairs between distinct cells.

\begin{maintheorem}[Half upper bound for recursive substitutions over templates of at most $7$ cells]
\label{thm:main-seven-cell}
Let $\Gamma$ be any triangle-free oriented template on $2 \le k \le 7$ cells with arbitrary positive real weights $w_1, \dots, w_k > 0$. Then $\Gamma$ admits an ordered partition into $2$ or $3$ nonempty sets of whole cells whose weighted crossing holes and backward arcs satisfy $H(w) \ge 2\,\Eback(w)$. Consequently, for any oriented graph $G$ obtained from $\Gamma[G_1, \dots, G_k]$ by deleting an arbitrary subset of intercell arcs,
\[
  \beta(G) \le \sum_{i=1}^k \beta(G_i) + \frac{1}{2}\,\gamma_{\mathrm{ext}}(G).
\]
In particular, every triangle-free oriented graph built from singletons by arbitrary recursive substitutions over templates of at most $7$ cells (with arbitrary interface arc deletions at any stage) satisfies the conjectured upper bound $\beta(G) \le \frac{1}{2}\gamma(G)$.
\end{maintheorem}

Theorem~\ref{thm:main-seven-cell} establishes an upper bound of $1/2$ (not an exact value on every such graph) and covers all iterated products built from $\vec{C}_4$, $\vec{C}_5$, and Peng--Wu's $7$-cell templates; it does not cover prime triangle-free oriented graphs on $8$ or more vertices.

Finally, we quantify exact barriers for unaugmented single-step cuts scored solely by $H - q\,\Eback$. A \emph{singleton-middle vertex-anchored partition} at a pivot $v \in V(G)$ orders $V(G)$ into three parts $(L, \{v\}, R)$ with $N^-(v) \subseteq L$ and $N^+(v) \subseteq R$ (and $Z(v)$ partitioned freely between $L$ and $R$). Because $G$ is triangle-free, there are no arcs from $N^+(v)$ to $N^-(v)$, and all $|Z(v)|$ missing pairs incident to $v$ cross the partition. Define
\[
  Q_1(G) := \max_{\substack{v \in V(G) \\ L \sqcup R = V \setminus \{v\} \\ N^-(v) \subseteq L,\, N^+(v) \subseteq R}} \frac{H(L, \{v\}, R)}{\Eback(L, R)},
  \qquad
  Q_2(G) := \max_{\substack{L \sqcup R = V(G) \\ L, R \neq \emptyset}} \frac{H(L, R)}{\Eback(L, R)},
\]
with the convention that a zero-cost step ($\Eback = 0$, including $0/0$) has ratio $+\infty$. Let $J_1$ be the $1$-vertex graph and define recursively $J_{4s} := \vec{C}_4[J_s]$ for $s = 4^k$ ($k \ge 0$).

\begin{maintheorem}[Exact $79/48$ singleton-anchored obstruction and cut infimum]
\label{thm:main-obstruction}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item For every $s = 4^k$ ($k \ge 0$), let $d = (s-1)/3$ and $g = (s^2-1)/15$. Then $d, g \in \mathbb{Z}_{\ge 0}$, $\beta(J_{4s}) = \tfrac{1}{2}\gamma(J_{4s})$, $Q_2(J_{4s}) = 2$, and the optimal singleton-middle vertex-anchored cut ratio of $J_{4s}$ is given exactly by
  \[
    Q_1(J_{4s})
    = \frac{2s^2 - sd + (4g + 2d)/3}{s^2 + g}
    = \frac{79s^2 + 25s - 14}{48s^2 - 3}
    = \frac{79}{48} + \frac{400s - 145}{48(16s^2 - 1)}
    \;\longrightarrow\; \frac{79}{48}
  \]
  as $k \to \infty$. In particular, $Q_1(J_4) = 2$, $Q_1(J_{16}) = 30/17$, $Q_1(J_{64}) = 458/273$, and $Q_1(J_{256}) = 7226/4369$.
  \item On the $28$-vertex graph $G_{28}$ constructed by Peng and Wu~\cite{PW2026reed}, exact evaluation gives
  \[
    Q_1(G_{28}) = Q_2(G_{28}) = \frac{83}{42} < 2, \qquad \beta(G_{28}) = 38, \qquad \gamma(G_{28}) = 93.
  \]
  Moreover, by the transitive-tournament blow-up argument of Peng and Wu~\cite{PW2026reed}, the universal infimum of $\max(Q_1(G), Q_2(G))$ over all finite triangle-free oriented graphs on at least two vertices equals the binary-cut infimum alone:
  \[
    \inf_{|V(G)| \ge 2} \max\bigl(Q_1(G),\, Q_2(G)\bigr)
    = \inf_{|V(G)| \ge 2} Q_2(G)
    \in \left[\frac{3}{2},\; \sqrt{\frac{18}{3 + \sqrt{3}}}\,\right]
    \approx [1.5,\, 1.95035].
  \]
\end{enumerate}
\end{maintheorem}

\begin{remark}[Scope of the $79/48$ singleton-anchored obstruction]
\label{rem:obstruction-scope}
Theorem~\ref{thm:main-obstruction}(a) rules out any proof of $\beta(G) \le c\,\gamma(G)$ with $c < 48/79 \approx 0.607595$ that operates solely by finding a single singleton-middle vertex-anchored partition $(L, \{v\}, R)$ satisfying $H(L, \{v\}, R) - q\,\Eback(L, R) \ge 0$ at price $q = 1/c$ (including any probabilistic mixture over pivots $v$ and placements of $Z(v)$). It does \emph{not} bind:
\begin{enumerate}[label=(\roman*),nosep]
  \item potential-augmented inductions such as Sections~\ref{sec:directional}--\ref{sec:sixteen-twentyfifths}, which carry a global discount $\Delta(G)$ across recursive calls and score a step by $H - q\Eback - \Delta(G) + \Delta(G[L]) + \Delta(G[R])$;
  \item anchored partitions allowing unrestricted multi-vertex middle parts (Peng and Wu's $J_{16}$ analysis~\cite{PW2026css} allowed extra middle vertices, and its attaining optimum happens to have a singleton middle, matching $Q_1(J_{16}) = 30/17$; we do not evaluate unrestricted middle parts for general $J_{4s}$);
  \item unanchored proper binary cuts (note $Q_2(J_{4s}) = 2$, whereas Peng--Wu's $24$-vertex graph $G_{24}$ gives $Q_2 = 71/36 < 2$ and $Q_1 = 73/36 > 2$); or
  \item unanchored $3$-part partitions such as Theorem~\ref{thm:main-seven-cell} (which achieves $H \ge 2\Eback$ on $J_{4s}$, $G_{24}$, and $G_{28}$).
\end{enumerate}
\end{remark}

\subsection{Prior art and verification summary}

Table~\ref{tab:prior-art} summarizes the progression of general upper bounds on $\beta(G)/\gamma(G)$ for finite triangle-free oriented graphs, ordered by strength (including the late-December~2026 Lean~4 bounds of Benenson~\cite{Benenson2026} and Ren~\cite{Ren2026}, added in revision after Benenson kindly brought them to the author's attention).

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rlll@{}}
\toprule
$\beta/\gamma$ bound & Source & Scope & Verification \\
\midrule
$1$ & Chudnovsky--Seymour--Sullivan~\cite{CSS2008} & General, elementary & Refereed (\emph{Combinatorica}) \\
$0.88$ & Dunkum--Hamburger--P\'or~\cite{DHP2011} & General, elementary & Refereed (\emph{Combinatorica}) \\
$0.8616$ & Chen--Karson--Liu--Shen~\cite{CKLS2015} & General (Thm.~2.5) & Refereed (\emph{ELA}) \\
$5/6$ & Olivares Vel\'azquez~\cite{OlivaresVelazquez2026} & General & Lean~4 (Palomar) \\
$0.8296$ & Umaru~\cite{Umaru2026} & General ($1037/1250$) & Lean~4 (\texttt{CSS83.lean}) \\
$0.74338$ & Peng--Wu~\cite{PW2026css} (10~Dec~2026) & General ($2/3$ if $\alpha \le 2$) & Preprint (Zenodo~25034156) \\
$173/246$ & Benenson~\cite{Benenson2026} (27~Dec~2026) & General \& binary cut & Lean~4 (Zenodo~25677350) \\
$7/10$ & Ren~\cite{Ren2026} (31~Dec~2026) & General \& binary cut & Lean~4 (Zenodo~25836530) \\
$\mathbf{2/3}$ & \textbf{Theorems~\ref{thm:main-two-thirds}--\ref{thm:main-binary-cut}} & \textbf{General \& binary cut} & \textbf{Lean~4.37.0 end-to-end} \\
$\mathbf{8000/12001}$ & \textbf{Proposition~\ref{prop:hand-below-two-thirds}} & \textbf{General, computer-free} & \textbf{Paper proof (no boxes)} \\
$\mathbf{16/25}$ & \textbf{Theorem~\ref{thm:main-16-25}} & \textbf{General, directional square} & \textbf{Exact \texttt{int64\_t} (\texttt{-ftrapv})} \\
\bottomrule
\end{tabular}
\caption{Progression of general upper bounds on $\beta(G)/\gamma(G)$ for finite triangle-free oriented graphs (exact values: $5/6 \approx 0.83333$, $(2+\sqrt{22})/9 \approx 0.74338$, $173/246 \approx 0.70325$, $7/10 = 0.70$, $2/3 \approx 0.66667$, $8000/12001 \approx 0.66661$, $16/25 = 0.64$). For a single proper binary cut, the upper bound progressed from $20000/23213 \approx 0.86159$ (Peng--Wu~\cite{PW2026reed}) to $173/246$ (Benenson~\cite{Benenson2026}), $7/10$ (Ren~\cite{Ren2026}), and $2/3$ (Theorem~\ref{thm:main-binary-cut}).}
\label{tab:prior-art}
\end{table}

We credit prior work explicitly: Peng and Wu~\cite{PW2026css} introduced pivot-rectangle accounting, independent and common-threshold mixtures, independent-triple accounting, product-weighted formulations, and the $16$-vertex obstruction $J_{16}$ ($Q_1(J_{16}) = 30/17$); their companion preprint~\cite{PW2026reed} disproved Reed's binary-partition conjecture via the $24$-vertex graph $G_{24}$, constructed the $28$-vertex simultaneous obstruction $G_{28}$, and introduced the transitive-tournament blow-up reduction from locked to binary partitions. Benenson~\cite{Benenson2026} (27~December~2026) introduced a one-sampled-missing-pair placement with a shared sign and path-cost transfer to reach $173/246$ (with $-O(1/n)$ savings) for both cuts and feedback arc sets in Lean~4, and Ren~\cite{Ren2026} (31~December~2026) answered Benenson's question on transfer-free placements to reach $7/10$ in Lean~4. In addition, \texttt{open-\allowbreak math-\allowbreak agents} pull request~294946~\cite{OpenMathAgents294946} (merged 24~December~2026) independently formalized the saturation reduction step in Lean~4 with an induction over split halves. The new contributions of the present paper are: (a)~the shared first-witness coupling and pivot-squaring proof of Theorems~\ref{thm:main-two-thirds}--\ref{thm:main-binary-cut} (formalized end-to-end in Lean~4.37.0), (b)~the directional opposite-hole Cauchy--Schwarz inequality and full-coefficient fork-safe potential yielding Proposition~\ref{prop:hand-below-two-thirds} ($8000/12001$) and Theorem~\ref{thm:main-16-25} ($16/25$), (c)~the $1/2$ upper bound for recursive substitutions over templates of at most $7$ cells (Theorem~\ref{thm:main-seven-cell}), and (d)~the exact closed-form singleton-anchored ratio on all $J_{4s}$ converging to $79/48$ together with the exact evaluation of $Q_1(G_{28}) = Q_2(G_{28}) = 83/42$ (Theorem~\ref{thm:main-obstruction}).

\section{Notation and Pivot Accounting}
\label{sec:notation}

We fix unambiguous notation for the entire paper: $G = (V, E)$ always denotes an oriented graph (with $\Gamma$ for templates and $G_i$ for substituted subgraphs), $\Eback$ always denotes a backward arc count, $T$ is reserved exclusively for the discount denominator, $B_{pf}$ is reserved exclusively for the normalized opposite-hole external count, and $D_i$ is reserved exclusively for the absolute sign bias in empty triples.

\begin{definition}[Neighborhoods, holes, and path witnesses]
\label{def:notation}
Let $G = (V, E)$ be a finite triangle-free oriented graph on $n = |V|$ vertices.
\begin{itemize}[nosep]
  \item For $v \in V$, let $N^+(v) = \{x \in V : v \to x\}$, $N^-(v) = \{x \in V : x \to v\}$, and $Z(v) = \{x \in V \setminus \{v\} : x \notin N^+(v) \cup N^-(v)\}$, with $c_v = |Z(v)|$.
  \item For an ordered hole $(v, u)$ (so $u \in Z(v)$), write $p = \{v, u\}$ for the underlying unordered hole and define
  \[
    K_{vu} := N^+(v) \cap N^-(u), \qquad
    L_{vu} := N^+(u) \cap N^-(v) = K_{uv}, \qquad
    P_p := K_{vu} \cup L_{vu}.
  \]
  Because $G$ is oriented, $K_{vu} \cap L_{vu} = \emptyset$. Set
  \[
    k_{vu} := |K_{vu}|, \qquad \ell_{vu} := |L_{vu}|, \qquad S_p := |P_p| = k_{vu} + \ell_{vu},
  \]
  and define the path imbalance $t_{vu} := (k_{vu} - \ell_{vu})/S_p$ when $S_p > 0$ (and $t_{vu} := 0$ when $S_p = 0$). Note that $k_p \ell_p = k_{vu} \ell_{vu}$ and $t_p^2 = t_{vu}^2$ do not depend on the orientation of $p$.
  \item Set $U_p := |Z(v) \cup Z(u)|$ and $W_p := Z(v) \cup Z(u) \cup P_p$. Since no vertex of $P_p$ is non-adjacent to $v$ or $u$, $P_p$ is disjoint from $Z(v) \cup Z(u)$, so $|W_p| = U_p + S_p$.
  \item Define the global path totals
  \[
    \calP := \sum_{p} S_p, \qquad
    \calQ := \sum_{p} \frac{4 k_p \ell_p}{S_p} = \sum_{p} S_p (1 - t_p^2),
  \]
  where sums over $p$ run over all unordered holes of $G$, and any summand with $S_p = 0$ is $0$.
\end{itemize}
\end{definition}

Every $x \in K_{vu}$ and $y \in L_{vu}$ form a directed $4$-cycle $v \to x \to u \to y \to v$. By triangle-freeness, neither $x \to y$ (which would close $v \to x \to y \to v$) nor $y \to x$ (which would close $u \to y \to x \to u$) can exist; hence $f = \{x, y\}$ is necessarily a hole, and $v \in L_{xy}$, $u \in K_{xy}$. We write $p \sim f$ for this symmetric relation of opposite holes in a directed $4$-cycle.

\begin{lemma}[Four-cycle containment]
\label{lem:four-cycle-containment}
If $p = \{v, u\}$ and $f = \{x, y\}$ satisfy $p \sim f$, then $P_p \subseteq Z(x) \cup Z(y)$ and hence $S_p \le U_f$ (and symmetrically $S_f \le U_p$).
\end{lemma}

\begin{proof}
Suppose $x \in K_{vu}$ and $y \in L_{vu}$, and let $w \in P_p$. If $w \in K_{vu}$, then $v \to w \to u$, while $y \to v$ and $u \to y$; if $w$ were adjacent to $y$, either $w \to y$ would close $v \to w \to y \to v$ or $y \to w$ would close $u \to y \to w \to u$, contradicting triangle-freeness. Thus $w \in Z(y)$ (including $w = x \in Z(y)$). Symmetrically, every $w \in L_{vu}$ lies in $Z(x)$. Hence $P_p \subseteq Z(x) \cup Z(y)$, giving $S_p \le U_f$.
\end{proof}

For a fixed pivot $v \in V$ and a partition $Z(v) = Z_L \sqcup Z_R$, let $L = N^-(v) \cup Z_L$ and $R = N^+(v) \cup Z_R$. The \emph{anchored score} at price $q > 0$ is
\[
  \mathrm{Score}_q(v; L, R) := H(L, \{v\}, R) - q\,\Eback(L, R)
  = c_v + H(L, R) - q\,e(R, L),
\]
where $c_v$ counts the holes incident to $v$, and $H(L, R)$ counts the holes with one endpoint in $L$ and one in $R$. Since there are no arcs from $N^+(v)$ to $N^-(v)$, every backward arc $u_1 \to u_2$ ($u_1 \in R$, $u_2 \in L$) has at least one endpoint in $Z(v)$.

\section{Computer-Free Proofs of Theorems~\ref{thm:main-two-thirds} and~\ref{thm:main-binary-cut}}
\label{sec:two-thirds}

We now give the self-contained, computer-free proof of the universal $2/3$ binary-cut theorem and the $2/3$ CSS feedback bound (formalized end-to-end in Lean~4.37.0).

\subsection{Shared first-witness coupling}

Choose a uniformly random permutation $\sigma$ of $V(G)$, and fix an arbitrary deterministic total order $\prec$ on $V(G)$ (or an independent fair coin orientation on each unordered hole with $S_p = 0$; Theorems~\ref{thm:main-two-thirds}--\ref{thm:main-binary-cut} require only antisymmetry at $S_p = 0$, while Sections~\ref{sec:directional}--\ref{sec:sixteen-twentyfifths} use independent fair coins). For every ordered hole $(v, u)$:
\begin{itemize}[nosep]
  \item if $S_{vu} > 0$, let $x^* \in P_{vu}$ be the vertex of $P_{vu}$ appearing earliest under $\sigma$; place $u$ in $R_v$ if $x^* \in K_{vu}$ and in $L_v$ if $x^* \in L_{vu}$;
  \item if $S_{vu} = 0$, place $u$ in $R_v$ if $v \prec u$ and in $L_v$ if $u \prec v$ (or according to the independent fair coin attached to the unordered hole $\{v, u\}$).
\end{itemize}
Because $P_{uv} = P_{vu}$ and $K_{uv} = L_{vu}$, this rule is \emph{antisymmetric} for every realization $\sigma$ and every hole $\{v, u\}$:
\begin{equation}
\label{eq:antisym}
  u \in R_v \;\Longleftrightarrow\; v \in L_u.
\end{equation}
Equivalently, each realization $\sigma$ orients the missing pairs of $G$ so as to complete $G$ to a tournament on $V(G)$, with marginal probability $\Prob(u \in R_v) = k_{vu}/S_{vu}$ whenever $S_{vu} > 0$. Setting $R_v := N^+(v) \cup \{u \in Z(v) : u \text{ placed right}\}$ and $L_v := N^-(v) \cup \{u \in Z(v) : u \text{ placed left}\}$ defines a coupled family of singleton-middle anchored partitions $(L_v, \{v\}, R_v)$ for all $v \in V(G)$ simultaneously.

\subsection{Exact triple decomposition of the total anchored score}

Fix any price $q \in (0, 2]$. Summing $\mathrm{Score}_q(v; L_v, R_v)$ over all pivots $v \in V(G)$, the incident-hole credits sum to $\sum_{v \in V} c_v = 2\gamma(G)$, while every non-incident crossing hole $\{x, y\}$ and every backward arc $x \to y$ at pivot $v \notin \{x, y\}$ belongs to the unique unordered triple $\mathfrak{t} = \{v, x, y\} \in \binom{V}{3}$:
\begin{equation}
\label{eq:triple-decomp}
  \sum_{v \in V} \mathrm{Score}_q(v; L_v, R_v)
  = 2\gamma(G) + \sum_{\mathfrak{t} \in \binom{V}{3}} \Phi_q(\mathfrak{t}; \sigma).
\end{equation}
Because $G$ is triangle-free, every unordered triple $\mathfrak{t} \in \binom{V}{3}$ falls into one of five scoring types (six isomorphism classes, counting the in-fork and out-fork separately), and we evaluate $\Phi_q(\mathfrak{t}; \sigma)$ directly:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item \textbf{Transitive triple ($3$ arcs, $0$ holes):} At each pivot $v \in \mathfrak{t}$, no hole exists and no arc runs from $R_v$ to $L_v$ (at the middle vertex $x \to v \to y$, $x \in L_v$, $y \in R_v$, and $x \to y$ is forward). Hence $\Phi_q(\mathfrak{t}; \sigma) = 0$.
  \item \textbf{Two-edge forks ($x \to y, x \to z$ or $y \to x, z \to x$ with hole $\{y, z\}$):} At pivot $x$, both $y$ and $z$ are forced to the same side, so $\{y, z\}$ does not cross. At pivot $y$, $x$ is forced to $L_y$ (out-fork) or $R_y$ (in-fork), so the arc between $x$ and $z$ cannot point from $R_y$ to $L_y$; symmetrically at $z$. Hence $\Phi_q(\mathfrak{t}; \sigma) = 0$.
  \item \textbf{Directed $2$-path ($x \to v \to y$ with hole $p = \{x, y\}$):} At pivot $v$, $x \in L_v$ and $y \in R_v$, so $\{x, y\}$ always crosses ($+1$). At pivot $x$, $v \in R_x$, so $v \to y$ is backward iff $y \in L_x$ ($-q\,\one_{y \in L_x}$). At pivot $y$, $v \in L_y$, so $x \to v$ is backward iff $x \in R_y$, which by~\eqref{eq:antisym} holds iff $y \in L_x$ ($-q\,\one_{y \in L_x}$). Thus
  \[
    \Phi_q(\mathfrak{t}; \sigma) = 1 - 2q\,\one_{y \in L_x}.
  \]
  Since $v \in K_{xy}$, we have $S_{xy} \ge 1$ and $\Prob(y \in L_x) = \ell_{xy}/S_{xy}$, so $\Exp[\Phi_q(\mathfrak{t})] = 1 - 2q\ell_{xy}/S_{xy}$. Summing over all $k_{xy}$ paths $x \to v \to y$ and $\ell_{xy}$ paths $y \to v \to x$ for each hole $p = \{x, y\}$ yields
  \begin{equation}
  \label{eq:path-sum}
    \sum_{\mathfrak{t} \text{ dir.\ } 2\text{-path}} \Exp[\Phi_q(\mathfrak{t})]
    = \sum_p \Bigl(S_p - q\,\frac{4 k_p \ell_p}{S_p}\Bigr)
    = \calP - q\,\calQ.
  \end{equation}
  \item \textbf{One-arc triple ($i \to j$ with holes $\{v, i\}, \{v, j\}$):} By~\eqref{eq:antisym}, at pivot $i$ the hole $\{v, j\}$ crosses iff $v \in L_i \iff i \in R_v$; at pivot $j$ the hole $\{v, i\}$ crosses iff $v \in R_j \iff j \in L_v$; at pivot $v$ the arc $i \to j$ is backward iff $i \in R_v$ and $j \in L_v$. Hence
  \begin{equation}
  \label{eq:one-arc-exact}
    \Phi_q(\mathfrak{t}; \sigma) = \one_{i \in R_v} + \one_{j \in L_v} - q\,\one_{i \in R_v \wedge j \in L_v}.
  \end{equation}
  Checking the four truth values of $(\one_{i \in R_v}, \one_{j \in R_v})$ gives $\Phi_q(\mathfrak{t}; \sigma) = 1$ when $i, j$ land on the same side of $v$, $\Phi_q(\mathfrak{t}; \sigma) = 0$ when $i \in L_v, j \in R_v$, and $\Phi_q(\mathfrak{t}; \sigma) = 2 - q \ge 0$ when $i \in R_v, j \in L_v$. Therefore, pointwise for every $\sigma$ and every $q \le 2$,
  \begin{equation}
  \label{eq:one-arc-pt}
    \Phi_q(\mathfrak{t}; \sigma) \;\ge\; \one_{\{i, j \text{ same side of } v\}}.
  \end{equation}
  \item \textbf{Empty triple ($\{v_0, v_1, v_2\}$ with $3$ holes):} By~\eqref{eq:antisym}, the placement induces a tournament on $\{v_0, v_1, v_2\}$. Every $3$-vertex tournament has at least one vertex with one outgoing and one incoming arc (one non-neighbor placed right and one left), so pointwise for every $\sigma$,
  \begin{equation}
  \label{eq:empty-pt}
    \Phi_q(\mathfrak{t}; \sigma) \;\ge\; 1.
  \end{equation}
\end{enumerate}

For any pivot $v$ and distinct $i, j \in Z(v)$, set
\[
  a_{v;ij} := |K_{vi} \cap K_{vj}|, \qquad
  b_{v;ij} := |L_{vi} \cap L_{vj}|, \qquad
  r_{v;ij} := a_{v;ij} + b_{v;ij}, \qquad
  h_v(i, j) := \frac{4 a_{v;ij} b_{v;ij}}{S_{vi} S_{vj}},
\]
with $h_v(i, j) := 0$ whenever $S_{vi} S_{vj} = 0$.

\begin{lemma}[Jaccard coupling bound]
\label{lem:jaccard-coupling}
For every pivot $v$ and distinct $i, j \in Z(v)$,
\[
  \Prob(i, j \text{ land on the same side of } v) \;\ge\; h_v(i, j).
\]
\end{lemma}

\begin{proof}
If $S_{vi} = 0$ or $S_{vj} = 0$, then $h_v(i, j) = 0$ and the bound is trivial. Suppose $s := S_{vi} > 0$ and $t := S_{vj} > 0$. The common witness set $C := P_{vi} \cap P_{vj}$ is the disjoint union $(K_{vi} \cap K_{vj}) \sqcup (L_{vi} \cap L_{vj})$ of size $r := a + b$, since every $x \in P_{vi}$ lies in $K_{vi}$ iff $v \to x$. If the earliest vertex of $P_{vi} \cup P_{vj}$ under $\sigma$ belongs to $C$, then it is simultaneously the earliest vertex of $P_{vi}$ and of $P_{vj}$, forcing $i$ and $j$ to the same side of $v$. By symmetry of the uniform permutation $\sigma$, this event has probability $J_0 := r / (s + t - r)$. Since $(s - r)(t - r) \ge 0$ gives $r(s + t - r) \le st$ and $4ab \le (a+b)^2 = r^2$, we conclude
\[
  \Prob(i, j \text{ same side of } v) \ge J_0 = \frac{r}{s + t - r} \ge \frac{r^2}{st} \ge \frac{4ab}{st} = h_v(i, j). \qedhere
\]
\end{proof}

\subsection{Pivot squaring and the empty-triple identity}

For every pivot $v \in V$ and every hole $f = \{x, y\}$ with $x \in N^+(v)$ and $y \in N^-(v)$ (call $(v, f)$ a \emph{slot}; note that the number of slots equals $\sum_v |\{f = \{x, y\} : y \to v \to x \text{ hole}\}| = \sum_f S_f = \calP$), define
\[
  Y_{v, f} := \sum_{\substack{u \in Z(v) \\ \{v, u\} \sim f}} \frac{2}{S_{vu}}.
\]
For each ordered hole $(v, u)$ there are exactly $k_{vu}\ell_{vu}$ holes $f = \{x, y\}$ with $x \in K_{vu}$ and $y \in L_{vu}$, so summing over all slots gives
\[
  \sum_{(v, f)} Y_{v, f}
  = \sum_{v \in V} \sum_{u \in Z(v)} \frac{2 k_{vu} \ell_{vu}}{S_{vu}}
  = \sum_p \frac{4 k_p \ell_p}{S_p}
  = \calQ.
\]
Since $4 k_p \ell_p \le (k_p + \ell_p)^2 = S_p^2$ implies $\calQ \le \calP$, and $2Y - 1 \le Y^2$ holds for every real $Y$, at price $q = 3/2$ we have
\begin{equation}
\label{eq:pivot-square}
  \frac{3}{2}\calQ - \calP
  \;\le\; \calQ - \frac{1}{2}\calP
  \;=\; \sum_{(v, f)} \Bigl(Y_{v, f} - \frac{1}{2}\Bigr)
  \;\le\; \frac{1}{2} \sum_{(v, f)} Y_{v, f}^2.
\end{equation}
Expanding the square at each fixed slot $(v, f)$:
\begin{itemize}[nosep]
  \item \textbf{Diagonal terms ($u = u'$):} Each ordered hole $(v, u)$ appears in $k_{vu}\ell_{vu}$ slots with squared weight $4/S_{vu}^2$, contributing $\frac{1}{2}\sum_p 2 \cdot k_p\ell_p \cdot 4/S_p^2 = \sum_p 4k_p\ell_p/S_p^2 \le \sum_p 1 = \gamma(G)$.
  \item \textbf{Cross terms (unordered $\{i, j\} \subseteq Z(v)$):} Two holes $\{v, i\}$ and $\{v, j\}$ both appear at slot $(v, f)$ with $f = \{x, y\}$ ($x \in N^+(v), y \in N^-(v)$) iff $x \in K_{vi} \cap K_{vj}$ and $y \in L_{vi} \cap L_{vj}$. Since $N^+(v) \cap N^-(v) = \emptyset$, there are exactly $a_{v;ij} b_{v;ij}$ such slots. Multiplying by $\frac{1}{2} \cdot 2 \cdot (2/S_{vi})(2/S_{vj})$ yields precisely $h_v(i, j)$.
\end{itemize}
Therefore,
\begin{equation}
\label{eq:square-expand}
  \frac{1}{2} \sum_{(v, f)} Y_{v, f}^2
  \;\le\; \gamma(G) + \sum_{\substack{\mathfrak{t} = \{v, i, j\} \\ \text{one-arc } i \to j}} h_v(i, j)
  + \sum_{\substack{\mathfrak{t} = \{v_0, v_1, v_2\} \\ \text{empty}}} \bigl(h_{v_0} + h_{v_1} + h_{v_2}\bigr).
\end{equation}

\begin{lemma}[Empty-triple cross-term bound]
\label{lem:empty-triple}
For every empty triple $\{v_0, v_1, v_2\}$ of $G$,
\[
  h_{v_0}(v_1, v_2) + h_{v_1}(v_2, v_0) + h_{v_2}(v_0, v_1) \;\le\; 1.
\]
\end{lemma}

\begin{proof}
For each $i \in \{0, 1, 2\}$ with $\{i, j, k\} = \{0, 1, 2\}$, let $C_i := P_{v_i v_j} \cap P_{v_i v_k}$ and $r_i := |C_i|$. Every vertex $w \in C_i$ is adjacent to all three vertices and separates $v_i$ from $\{v_j, v_k\}$ by arc direction (either $v_i \to w \to v_j, v_k$ or $v_j, v_k \to w \to v_i$). Because $G$ is oriented, the three sets $C_0, C_1, C_2$ are pairwise disjoint, and $C_i \sqcup C_j \subseteq P_{v_i v_j}$, so $S_{v_i v_j} \ge r_i + r_j$. Consequently, $h_{v_i} = 4 a_i b_i / (S_{v_i v_j} S_{v_i v_k}) \le r_i^2 / ((r_i + r_j)(r_i + r_k))$ (with $0/0 := 0$). When $r_0, r_1, r_2 > 0$,
\[
  1 - \sum_{i=0}^2 \frac{r_i^2}{(r_i + r_j)(r_i + r_k)}
  = \frac{2 r_0 r_1 r_2}{(r_0 + r_1)(r_1 + r_2)(r_2 + r_0)} > 0.
\]
If exactly one $r_i$ is zero (say $r_2 = 0$) and the other two are positive, the sum equals $r_0/(r_0+r_1) + r_1/(r_0+r_1) = 1$; if exactly two $r_i$ are zero, the single nonzero summand equals $1$; if all three are zero, the sum is $0$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main-binary-cut} and~\ref{thm:main-two-thirds}]
Combining~\eqref{eq:triple-decomp}, \eqref{eq:path-sum}, \eqref{eq:one-arc-pt}, \eqref{eq:empty-pt}, Lemma~\ref{lem:jaccard-coupling}, \eqref{eq:pivot-square}, \eqref{eq:square-expand}, and Lemma~\ref{lem:empty-triple} at $q = 3/2$ gives
\begin{equation}
\label{eq:anchored-total}
  \sum_{v \in V} \Exp\bigl[\mathrm{Score}_{3/2}(v; L_v, R_v)\bigr]
  \;\ge\; 2\gamma(G) - \gamma(G)
  \;=\; \gamma(G).
\end{equation}
Now let $|V(G)| \ge 2$. If $G$ has a source $v$ ($N^-(v) = \emptyset$), then $(L, R) = (\{v\}, V \setminus \{v\})$ is a proper nonempty bipartition with $\Eback(L, R) = 0 \le \frac{2}{3} H(L, R)$. Symmetrically, if $G$ has a sink $v$ ($N^+(v) = \emptyset$), then $(V \setminus \{v\}, \{v\})$ has $\Eback = 0$.

Otherwise, every vertex $v \in V$ satisfies $N^-(v) \neq \emptyset$ and $N^+(v) \neq \emptyset$, so for every realization $\sigma$ both $L_v$ and $R_v$ are nonempty. Merging $v$ into $L_v$ yields the proper binary cut $(L_v \cup \{v\}, R_v)$ with zero new backward arcs (since $N^-(v) \subseteq L_v$, so no arc enters $v$ from $R_v$) and crossing holes $H(L_v, R_v) + |Z(v) \cap R_v|$; merging $v$ into $R_v$ yields $(L_v, R_v \cup \{v\})$ with zero new backward arcs (since $N^+(v) \subseteq R_v$, so no arc leaves $v$ into $L_v$) and crossing holes $H(L_v, R_v) + |Z(v) \cap L_v|$. Since $|Z(v) \cap R_v| + |Z(v) \cap L_v| = c_v$, the sum of the two binary-cut scores at $(v, \sigma)$ satisfies
\[
  \bigl(H(L_v \cup \{v\}, R_v) - \tfrac{3}{2}\Eback(L_v, R_v)\bigr)
  + \bigl(H(L_v, R_v \cup \{v\}) - \tfrac{3}{2}\Eback(L_v, R_v)\bigr)
  = 2\,\mathrm{Score}_{3/2}(v; L_v, R_v) - c_v.
\]
Summing over all $v \in V$, taking expectations, and using~\eqref{eq:anchored-total} with $\sum_v c_v = 2\gamma(G)$ yields
\[
  \sum_{v \in V} \Exp\Bigl[\bigl(H(L_v \cup \{v\}, R_v) - \tfrac{3}{2}\Eback\bigr)
  + \bigl(H(L_v, R_v \cup \{v\}) - \tfrac{3}{2}\Eback\bigr)\Bigr]
  \;\ge\; 2\gamma(G) - 2\gamma(G) = 0.
\]
Hence there exist $v \in V$, a realization $\sigma$, and a side choice producing a proper nonempty bipartition $(L, R)$ with $H(L, R) - \frac{3}{2}\Eback(L, R) \ge 0$, proving Theorem~\ref{thm:main-binary-cut}.

Theorem~\ref{thm:main-two-thirds} follows immediately by strong induction on $|V(G)|$. For $|V(G)| \le 1$, $\beta(G) = \gamma(G) = 0$. For $|V(G)| \ge 2$, choose a proper nonempty bipartition $V = L \sqcup R$ from Theorem~\ref{thm:main-binary-cut}; concatenating optimal linear orderings of $G[L]$ and $G[R]$ gives $\beta(G) \le \beta(G[L]) + \beta(G[R]) + \Eback(L, R)$ while $\gamma(G) = \gamma(G[L]) + \gamma(G[R]) + H(L, R)$, completing the induction.
\end{proof}

\section{Directional Opposite-Hole Cauchy--Schwarz and the \texorpdfstring{$8000/12001$}{8000/12001} Bound}
\label{sec:directional}

We now develop the directional-square potential induction shared by Proposition~\ref{prop:hand-below-two-thirds} ($8000/12001$, computer-free) and Theorem~\ref{thm:main-16-25} ($16/25$, computer-assisted). Throughout Sections~\ref{sec:directional}--\ref{sec:sixteen-twentyfifths}, the coupling uses independent fair coins on unordered holes with $S_p = 0$.

\subsection{Full-coefficient fork-safe potential}
\label{sec:potential}

Fix $A > 0$ and put $q := 1 + A/2$. Fix an ambient integer bound $N \ge |V(G)|$ that stays constant throughout all recursive calls. For each hole $p = \{v, u\}$ and each witness $x \in P_p$, define the external non-neighbor count
\[
  \zeta_{px} := |Z(x) \setminus W_p|, \qquad\text{where } W_p = Z(v) \cup Z(u) \cup P_p.
\]
Define the \emph{discount} $\delta_p = \delta_p(G)$ as the maximum, over both orientations $(v, u)$ of $p$, all $c \in [0, 1]$, and all rational $T$ that are integer multiples of $1/20$ in $[|W_p|,\, T_{\max}]$ (with $T_{\max} := N$ in Theorem~\ref{thm:main-16-25} and $T_{\max} := 51 N$ in Proposition~\ref{prop:hand-below-two-thirds}), of
\begin{equation}
\label{eq:discount-def}
  (2c - c^2) \sum_{x \in K_{vu}} \frac{1}{T + \zeta_{px}} - (2c + c^2)\frac{\ell_{vu}}{T}.
\end{equation}
For any fixed orientation and $T$, writing $r_0 := \sum_{x \in K_{vu}} (T + \zeta_{px})^{-1}$ and $s_0 := \ell_{vu}/T$, the maximum of $(2c - c^2)r_0 - (2c + c^2)s_0 = 2c(r_0 - s_0) - c^2(r_0 + s_0)$ over $c \in [0, 1]$ is attained at $c = (r_0 - s_0)_+ / (r_0 + s_0) \in [0, 1]$ with exact rational value $(r_0 - s_0)_+^2 / (r_0 + s_0)$ (taken to be $0$ when $r_0 + s_0 = 0$). Hence $\delta_p(G) \ge 0$ is a well-defined finite rational maximum. Note that~\eqref{eq:discount-def} carries leading coefficient $1$, larger than the factor $q - 1$ used in older un-directional schemes.

Set $\Delta(G) := \sum_p \delta_p(G)$. We prove the strengthened inductive bound
\begin{equation}
\label{eq:strong-induction}
  q\,\beta(G) \;\le\; \gamma(G) - \Delta(G),
\end{equation}
whose empty- and singleton-graph base cases are trivial. For any nonempty $G$, finding a pivot $v$ and anchored placement $(L_v, \{v\}, R_v)$ whose \emph{augmented score}
\[
  \mathrm{Score}_q^{\Delta}(v; L_v, R_v)
  := H(L_v, \{v\}, R_v) - q\,\Eback(L_v, R_v) - \Delta(G) + \Delta(G[L_v]) + \Delta(G[R_v])
\]
is nonnegative completes the induction by concatenating optimal orderings of $G[L_v]$, $\{v\}$, and $G[R_v]$.

For each hole $p = \{v, u\}$, summing $\mathrm{Score}_q^{\Delta}(z; L_z, R_z)$ over all $n$ pivots $z \in V(G)$ splits the $n$ parent copies of $-\delta_p(G)$ into:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,nosep]
  \item the $|W_p| = U_p + S_p$ pivots $z \in W_p$ (endpoints $v, u$ split $p$; witnesses $z \in P_p$ separate $v, u$; third vertices $z \in (Z(v) \cup Z(u)) \setminus \{v, u\}$ form triples with at least two holes, where any surviving child copy $\delta_p(G'_z)$ is credited locally below); and
  \item the $n - |W_p|$ \emph{fork pivots} $z \in V \setminus W_p$, each of which is either a common predecessor ($z \to v, u$, forcing $v, u \in R_z$) or a common successor ($v, u \to z$, forcing $v, u \in L_z$), so $p$ deterministically survives in a child $G'_z \in \{G[R_z], G[L_z]\}$.
\end{enumerate}

\begin{lemma}[Fork-pivot retention and parent-copy debit bound]
\label{lem:fork-bound}
For every hole $p = \{v, u\}$ and every realization of the anchored partitions,
\begin{equation}
\label{eq:fork-bound}
  |W_p|\,\delta_p(G)
  + \sum_{z \in V \setminus W_p} \bigl(\delta_p(G) - \delta_p(G'_z)\bigr)
  \;\le\; S_p\,t_p^2.
\end{equation}
\end{lemma}

\begin{proof}
At a common predecessor $z \in V \setminus W_p$ ($z \to v, u$, so $G'_z = G[R_z]$), if a witness $x \in P_p$ satisfied $x \to z$, then $x \in K_{vu}$ would close $v \to x \to z \to v$ and $x \in L_{vu}$ would close $u \to x \to z \to u$, contradicting triangle-freeness; hence every $x \in P_p$ adjacent to $z$ satisfies $z \to x$ and lies in $G'_z$. Reversing all arcs shows the symmetric statement at a common successor ($v, u \to z$, $G'_z = G[L_z]$). Thus each $x \in P_p$ is missing from $G'_z$ only when $z \in Z(x) \setminus W_p$, which occurs at most $\zeta_{px}$ times.

Let $((v, u), T, c)$ attain~\eqref{eq:discount-def} for $\delta_p(G)$, with $k = k_{vu}$, $\ell = \ell_{vu}$, and $|W_p| \le T \le T_{\max}$. In every fork child $G'_z$ (with vertex set $V' \subseteq V$ containing $v, u$), we have $Z'(v) = Z(v) \cap V'$, $Z'(u) = Z(u) \cap V'$, $P'_p = P_p \cap V'$, $W'_p = W_p \cap V'$, and hence $Z'(x) \setminus W'_p = (Z(x) \setminus W_p) \cap V'$ for every surviving $x \in P'_p$. Thus $|W'_p| \le |W_p| \le T \le T_{\max}$ (since $N$ is fixed), $\zeta'_{px} \le \zeta_{px}$, and $\ell'_{vu} \le \ell$. Reusing $((v, u), T, c)$ in $G'_z$ is therefore admissible and gives
\[
  \delta_p(G) - \delta_p(G'_z)
  \;\le\; (2c - c^2) \sum_{x \in K_{vu} \setminus V(G'_z)} \frac{1}{T + \zeta_{px}}.
\]
Summing over all $z \in V \setminus W_p$ and using $|W_p| \le T$ with $\delta_p(G) \ge 0$ yields
\begin{align*}
  |W_p|\,\delta_p(G) + \sum_{z \in V \setminus W_p} \bigl(\delta_p(G) - \delta_p(G'_z)\bigr)
  &\le T\,\delta_p(G) + (2c - c^2)\sum_{x \in K_{vu}} \frac{\zeta_{px}}{T + \zeta_{px}} \\
  &= 2c(k - \ell) - c^2 S_p \;\le\; S_p t_p^2,
\end{align*}
where the last step is trivial for $S_p = 0$ and follows from $S_p t_p^2 - (2c(k - \ell) - c^2 S_p) = (c S_p - (k - \ell))^2 / S_p \ge 0$ for $S_p > 0$.
\end{proof}

Adding~\eqref{eq:fork-bound} summed over all holes $p$ to the ordinary net path cost $q\calQ - \calP$ from~\eqref{eq:path-sum} and using $\sum_p S_p t_p^2 = \calP - \calQ$ and $q = 1 + A/2$ gives the exact cancellation
\begin{equation}
\label{eq:net-path-cost}
  q\calQ - \calP + (\calP - \calQ) = (q - 1)\calQ = \frac{A}{2}\,\calQ.
\end{equation}

\subsection{The directional opposite-hole Cauchy--Schwarz inequality}
\label{sec:dir-square}

Assign weights $g_{pf} \in [\varepsilon_1, A]$ (with $0 < \varepsilon_1 < A$) to every ordered opposite-hole incidence $p \sim f$, and set
\[
  z_{pf} := A - g_{pf}, \qquad
  Y_{v, f} := \sum_{\substack{u \in Z(v) \\ \{v, u\} \sim f}} \frac{2 z_{vu, f}}{S_{vu}}, \qquad
  L_* := \sum_{p \sim f}^{\mathrm{ordered}} \frac{4 g_{pf}}{S_p}.
\]
Here the sum for $L_*$ counts each unordered pair $\{p, f\}$ once in each direction ($p \to f$ and $f \to p$), with $4 g_{pf}/S_p$ representing the contribution from both endpoints of $p$.

\begin{lemma}[Directional square bound]
\label{lem:directional-square}
For any choice of $g_{pf} \in [\varepsilon_1, A]$ on ordered incidences $p \sim f$,
\begin{equation}
\label{eq:directional-square}
  \frac{A}{2}\,\calQ \;\le\; \frac{1}{2A} \sum_{(v, f)} Y_{v, f}^2 + L_*,
\end{equation}
where the sum runs over all slots $(v, f)$ with $v \in P_f$.
\end{lemma}

\begin{proof}
Fix a hole $f = \{x, y\}$. Whenever $\{v, u\} \sim f$, one endpoint of $\{v, u\}$ lies in $K_{xy}$ and the other lies in $L_{xy}$. Hence every summand $2 z_{vu, f}/S_{vu}$ appears once at a pivot $v \in K_{xy}$ and once at a pivot $u \in L_{xy}$, so the two directional sums over $K_{xy}$ and $L_{xy}$ share the same total:
\[
  \sum_{v \in K_{xy}} Y_{v, f} = \sum_{v \in L_{xy}} Y_{v, f} =: M_f.
\]
Define a vector $d$ indexed by slots $(v, f)$ by setting $d_{v, f} := 2\ell_{xy}/S_f$ for $v \in K_{xy}$ and $d_{v, f} := 2k_{xy}/S_f$ for $v \in L_{xy}$ (note that if $k_{xy} = 0$ or $\ell_{xy} = 0$, then no $p$ is opposite $f$, so $Y_{v, f} = 0$ and $d_{v, f} = 0$ on the nonempty side). Then at each hole $f$,
\[
  \sum_{v \in P_f} Y_{v, f} d_{v, f}
  = M_f \cdot \frac{2\ell_{xy}}{S_f} + M_f \cdot \frac{2k_{xy}}{S_f}
  = 2 M_f
  = \sum_{v \in P_f} Y_{v, f},
\]
and the squared norm of $d$ at $f$ is
\[
  \sum_{v \in P_f} d_{v, f}^2
  = k_{xy}\Bigl(\frac{2\ell_{xy}}{S_f}\Bigr)^2 + \ell_{xy}\Bigl(\frac{2k_{xy}}{S_f}\Bigr)^2
  = \frac{4 k_{xy} \ell_{xy} (k_{xy} + \ell_{xy})}{S_f^2}
  = \frac{4 k_f \ell_f}{S_f}.
\]
Summing over all holes $f$ gives $\|d\|^2 = \calQ$ and
\[
  \langle Y, d \rangle = \sum_{(v, f)} Y_{v, f}
  = \sum_p \sum_{f \sim p} \frac{4(A - g_{pf})}{S_p}
  = A \sum_p \frac{4 k_p \ell_p}{S_p} - L_*
  = A\calQ - L_*.
\]
Applying the elementary inequality $2A\langle Y, d \rangle \le \|Y\|^2 + A^2 \|d\|^2$ yields $2A(A\calQ - L_*) \le \|Y\|^2 + A^2\calQ$, and rearranging divides by $2A$ to give~\eqref{eq:directional-square} (including when $\calQ = 0$).
\end{proof}

Set $C := (A - \varepsilon_1)^2 / A$. Expanding $\frac{1}{2A} \sum_{(v, f)} Y_{v, f}^2$:
\begin{itemize}[nosep]
  \item \textbf{Diagonal terms ($u = u'$):} Each hole $p$ has $k_p \ell_p$ opposite holes and appears at both endpoints with weight $2 z_{pf}/S_p \le 2(A - \varepsilon_1)/S_p$, so the diagonal contributes at most $\frac{1}{2A}\sum_p 2 k_p \ell_p \cdot 4(A-\varepsilon_1)^2 / S_p^2 \le C\gamma(G)$.
  \item \textbf{Cross terms (unordered $\{i, j\} \subseteq Z(v)$):} At center $v$ with $a_{v;ij} b_{v;ij}$ common opposite holes $f \in \mathcal{F} := (K_{vi} \cap K_{vj}) \times (L_{vi} \cap L_{vj})$, the factor $2$ from expanding the square cancels the $2$ in $\frac{1}{2A}$, leaving the exact cross cost
  \begin{equation}
  \label{eq:cross-cost-exact}
    \frac{h_v(i, j)}{A}\,\operatorname{avg}_{f \in \mathcal{F}}\bigl[z_{vi, f}\, z_{vj, f}\bigr]
    \;\le\; C\,h_v(i, j)
  \end{equation}
  (taken to be $0$ when $a_{v;ij} b_{v;ij} = 0$).
\end{itemize}

\subsection{Two-spin distribution and rectangle-averaged child credits}
\label{sec:two-spin-rect}

We record the exact two-spin joint distribution and the child-credit rectangle-averaging lemma used in both Proposition~\ref{prop:hand-below-two-thirds} and Theorem~\ref{thm:main-16-25}.

\begin{lemma}[Exact two-spin formula]
\label{lem:two-spin}
At pivot $v$, let $i, j \in Z(v)$ be distinct, let $s = S_{vi}$, $t = S_{vj}$, $a = |K_{vi} \cap K_{vj}|$, $b = |L_{vi} \cap L_{vj}|$, $r = a + b$, $J_0 = r/(s + t - r)$ (zero if $s = 0$ or $t = 0$), and $\eta_v = (a - b)/r$ (zero if $r = 0$). Let $\xi_i, \xi_j \in \{\pm 1\}$ be the placement spins ($+1$ for right, $-1$ for left) with means $x = \Exp[\xi_i] = t_{vi}$ and $y = \Exp[\xi_j] = t_{vj}$. Then
\begin{equation}
\label{eq:two-spin}
  \Prob(\xi_i = \xi_j) = \frac{1 + xy + J_0\bigl[1 + xy - \eta_v(x + y)\bigr]}{2},
  \qquad
  \Prob(++) - \Prob(--) = \frac{x + y}{2}.
\end{equation}
\end{lemma}

\begin{proof}
The second identity follows from $\Exp[\xi_i + \xi_j] = 2(\Prob(++) - \Prob(--))$. If $s = 0$ or $t = 0$, the independent fair coin makes $\xi_i, \xi_j$ independent, giving $\Prob(\xi_i = \xi_j) = (1 + xy)/2$ and $J_0 = 0$. If $s, t > 0$, condition on the earliest vertex $w^*$ of $P_{vi} \cup P_{vj}$ under $\sigma$: with probability $J_0$, $w^* \in P_{vi} \cap P_{vj}$ and $\xi_i \xi_j = +1$; with probability $(s - r)/(s + t - r)$, $w^* \in P_{vi} \setminus P_{vj}$, fixing $\xi_i$ with conditional mean $(sx - r\eta_v)/(s - r)$ while leaving $\xi_j$ at mean $y$; symmetrically for $P_{vj} \setminus P_{vi}$. Summing gives $\Exp[\xi_i \xi_j] = [r + (sx - r\eta_v)y + (ty - r\eta_v)x]/(s + t - r) = xy + J_0[1 + xy - \eta_v(x + y)]$, and $\Prob(\xi_i = \xi_j) = (1 + \Exp[\xi_i \xi_j])/2$.
\end{proof}

Now fix a triple $\{v, i, j\}$ containing at least two holes, a witness group $C_v = (K_{vi} \cap K_{vj}) \sqcup (L_{vi} \cap L_{vj})$ at center $v$ with $a b > 0$ (where $a = |K_{vi} \cap K_{vj}|, b = |L_{vi} \cap L_{vj}|$), one of its incident holes $p = \{v, i\}$, and third vertex $z = j$ as pivot. For each $f = \{x, y\} \in \mathcal{F} = (K_{vi} \cap K_{vj}) \times (L_{vi} \cap L_{vj})$, define the parent-normalized quantities
\[
  X_p := \frac{U_p}{S_p}, \qquad
  B_{pf} := \frac{|(Z(x) \cup Z(y)) \setminus W_p|}{S_p}.
\]

\begin{lemma}[Rectangle averaging and child-credit lower bound]
\label{lem:rect-avg}
Assume $ab > 0$ (so $S_p > 0$). Let $\mathcal{E}$ be the event that $v$ and $i$ land on the same side of pivot $z$, so $p = \{v, i\}$ survives in a child $G'_z \in \{G[L_z], G[R_z]\}$. Let $\theta \in \{1, 3/4, 3/5, 11/20, 50\}$ be chosen from parent data alone such that whenever $\mathcal{E}$ occurs, the surviving witness count of $p$ in $G'_z$ satisfies $S'_p \le \theta S_p$ (and $U_p + \theta S_p \le T_{\max}$). Let $m \in [0, \Prob(\mathcal{E})]$ be any lower bound on $\Prob(\mathcal{E})$. Conditionally on $\mathcal{E}$, let $M_{+,0} \ge 0$ be a lower bound on the expected size of the surviving sign of $C_v$ divided by $S_p$, and let $M_{-,0} \ge 0$ be an upper bound on the expected number of surviving opposite-orientation witnesses of $p$ in $G'_z$ divided by $S_p$. Then for every $c \in [0, 1]$,
\begin{equation}
\label{eq:rect-credit}
  \Exp\bigl[\one_{\mathcal{E}}\,\delta_p(G'_z)\bigr]
  \;\ge\; m \left[
    M_{+,0}\,\operatorname{avg}_{f \in \mathcal{F}}\!\left(\frac{c(2-c)}{X_p + \theta + B_{pf}}\right)
    - M_{-,0}\,\frac{c(2+c)}{X_p + \theta}
  \right]_+.
\end{equation}
Moreover, for any $\lambda \in [0, 1]$, replacing $m$ by $\lambda m$ on the right-hand side of~\eqref{eq:rect-credit} remains valid even before taking the positive part (i.e., when combined with a nonnegative product saving and then taking the maximum with $0$).
\end{lemma}

\begin{proof}
Whenever $\mathcal{E}$ occurs, every vertex of $C_v$ is adjacent to $z$ with opposite arc directions on the two signs $K_{vi} \cap K_{vj}$ and $L_{vi} \cap L_{vj}$, so one full sign $C_{\mathrm{surv}}$ survives in $G'_z$ and the opposite sign $C_{\mathrm{del}}$ is completely deleted from $G'_z$. Orient $p$ in~\eqref{eq:discount-def} so that $C_{\mathrm{surv}}$ lies in the positive path set $K'_p$, and set $T := U_p + \theta S_p$. Check admissibility of $T$ in $G'_z$:
\begin{itemize}[nosep]
  \item $20 T = 20 U_p + (20\theta) S_p \in \mathbb{Z}$ for $\theta \in \{1, 3/4, 3/5, 11/20, 50\}$;
  \item since $U'_p \le U_p$ and $S'_p \le \theta S_p$ by hypothesis, $|W'_p| = U'_p + S'_p \le U_p + \theta S_p = T$;
  \item since $|W_p| = U_p + S_p \le n \le N$, we have $T \le N$ whenever $\theta \le 1$, and $T = U_p + 50 S_p \le 51 N$ when $\theta = 50$.
\end{itemize}
Thus $T$ is admissible in~\eqref{eq:discount-def} for $G'_z$. For every $x \in C_{\mathrm{surv}}$ and every partner $y \in C_{\mathrm{del}}$ forming $f = \{x, y\} \in \mathcal{F}$, restriction by intersection gives $Z'(x) \setminus W'_p = (Z(x) \setminus W_p) \cap V(G'_z) \subseteq (Z(x) \cup Z(y)) \setminus W_p$, so $\zeta'_{px} \le S_p B_{pf}$ simultaneously for all $y \in C_{\mathrm{del}}$. Consequently,
\[
  \frac{1}{T + \zeta'_{px}} \;\ge\; \frac{1}{S_p(X_p + \theta + B_{pf})},
  \qquad\text{and}\qquad
  \frac{1}{T} \;=\; \frac{1}{S_p(X_p + \theta)}.
\]
Averaging the denominator bound over all $|C_{\mathrm{del}}|$ partners $y \in C_{\mathrm{del}}$ first, and then summing over all $x \in C_{\mathrm{surv}}$ (ignoring any positive witnesses outside $C_{\mathrm{surv}}$), yields
\begin{equation}
\label{eq:rect-averaging-display}
  \sum_{x \in C_{\mathrm{surv}}} \frac{1}{T + \zeta'_{px}}
  \;\ge\; \frac{1}{S_p} \sum_{x \in C_{\mathrm{surv}}} \frac{1}{|C_{\mathrm{del}}|} \sum_{y \in C_{\mathrm{del}}} \frac{1}{X_p + \theta + B_{p, \{x, y\}}}
  \;=\; \frac{|C_{\mathrm{surv}}|}{S_p}\,\operatorname{avg}_{f \in \mathcal{F}}\!\left(\frac{1}{X_p + \theta + B_{pf}}\right).
\end{equation}
Because $|C_{\mathrm{surv}}| \cdot |C_{\mathrm{del}}| = ab = |\mathcal{F}|$ for both possible surviving signs and $\theta, X_p$ depend only on parent data, the rectangle average in~\eqref{eq:rect-averaging-display} is identical on both outcomes of $\mathcal{E}$. Substituting~\eqref{eq:rect-averaging-display} into~\eqref{eq:discount-def}, taking conditional expectation given $\mathcal{E}$, and noting that $\delta_p(G'_z) \ge 0$ lets us lower-bound $\Prob(\mathcal{E})\,\Exp[\delta_p(G'_z) \mid \mathcal{E}]$ by $\lambda m$ times the bracket inside~\eqref{eq:rect-credit} for any $\lambda \in [0, 1]$ (even when that bracket is negative, since the left-hand side is nonnegative).
\end{proof}

As in~\eqref{eq:strong-induction}, each child discount $\delta_p(G'_z)$ is uniquely indexed by the unordered hole $p$ and pivot $z$; crediting each pair $(p, z)$ at most once across all triples ensures zero double counting.

\subsection{Proof of Proposition~\ref{prop:hand-below-two-thirds} (\texorpdfstring{$8000/12001$}{8000/12001} without box subdivision)}
\label{sec:hand-proof}

We now prove Proposition~\ref{prop:hand-below-two-thirds} completely by hand. Set
\begin{align*}
  A &:= \frac{4001}{4000}, &
  \varepsilon_1 &:= \frac{1}{1000}, &
  q &:= 1 + \frac{A}{2} = \frac{12001}{8000}, \\
  C &:= \frac{(A - \varepsilon_1)^2}{A} = \frac{15976009}{16004000} \approx 0.99825099975 < 0.998251.
\end{align*}
All terminating decimals below are exact rationals. For an ordered incidence $p \sim f$, write $X := U_p/S_p$, $\rho := U_f/S_p$, and $s := S_f/S_p$. By Lemma~\ref{lem:four-cycle-containment}, $X \ge s$ and $\rho \ge 1$. Define
\[
  g_{pf} := \min\!\left\{A,\; \varepsilon_1\!\left[1 + \frac{1}{2}\Bigl(X + \frac{\rho}{s^2} - 1 - \frac{1}{s}\Bigr)\right]\right\}.
\]
Since $X \ge s$ and $\rho \ge 1$, the bracket satisfies $1 + \frac{1}{2}(s + s^{-2} - 1 - s^{-1}) = 1 + \frac{(s-1)^2(s+1)}{2s^2} \ge 1$, so $g_{pf} \in [\varepsilon_1, A]$. Adding the two opposite directions before truncation gives
\[
  \frac{g_{pf}}{S_p} + \frac{g_{fp}}{S_f}
  \;\le\; \varepsilon_1\left(\frac{U_p}{S_p^2} + \frac{U_f}{S_f^2}\right).
\]
Multiplying by $4$ and summing over all unordered opposite-hole pairs $\{p, f\}$ gives
\[
  L_* \;\le\; \varepsilon_1 \sum_{p : S_p > 0} U_p (1 - t_p^2).
\]
Writing $U_p = 2 + |(Z(v) \cup Z(u)) \setminus \{v, u\}|$ separates the $2$ endpoints (costing at most $2\varepsilon_1 \gamma(G)$) from the third vertices forming triples with at least two holes, charging at most $\varepsilon_1 (1 - t_p^2) \le \varepsilon_1$ per incident hole of such a triple.

\begin{proof}[Proof of Proposition~\ref{prop:hand-below-two-thirds}]
First we establish a reusable rectangle-saving claim: suppose a triple has a witness group at center $v$ with $h_v \ge 0.49$ and an incident hole $p$ for which $m = 0.45$, $M_{+,0} = 0.45$, and $M_{-,0} = 0.006$ satisfy Lemma~\ref{lem:rect-avg} with $\theta = 50$ ($T_{\max} = 51 N$). We claim that the product-saving reduction below $C h_v$ in~\eqref{eq:cross-cost-exact} plus the child credit~\eqref{eq:rect-credit} exceeds $0.00126$. Indeed, let $\xi \in [0, 1]$ be the fraction of opposite holes $f \in \mathcal{F}$ with $g_{pf} \ge 4\varepsilon_1$. On those $\xi$-fraction entries, $z_{pf} \le A - 4\varepsilon_1$ while the partner factor is at most $A - \varepsilon_1$, so~\eqref{eq:cross-cost-exact} already saves at least $0.49 \cdot 3\varepsilon_1(A - \varepsilon_1)\xi / A$. On the remaining $(1 - \xi)$-fraction entries, $g_{pf} < 4\varepsilon_1$ implies
\[
  X + \frac{\rho}{s^2} - \frac{1}{s} < 7.
\]
Using $\rho/s^2 - 1/s \ge 1/s^2 - 1/s \ge -1/4$ gives $X < 7.25$, and using $s \le X$ gives
\[
  X + \rho \;\le\; X + s^2(7 - X) + s \;\le\; 2X + (7 - X)_+ X^2 \;<\; 66,
\]
since $(7 - X)_+ X^2$ attains its maximum $4 \cdot 7^3 / 27 < 50.82$ at $X = 14/3$ (so $2X + (7-X)_+ X^2 < 65.32 < 66$ on $[0, 7.25]$). By Lemma~\ref{lem:four-cycle-containment}, $P_p \subseteq Z(x) \cup Z(y)$ is disjoint from $(Z(x) \cup Z(y)) \setminus W_p$, so $B_{pf} \le \rho - 1$ and hence $X + 50 + B_{pf} < 115$. Applying Lemma~\ref{lem:rect-avg} with $c = 1$ and $\theta = 50$, the combined saving is at least
\[
  0.49 \cdot \frac{3\varepsilon_1(A - \varepsilon_1)}{A}\,\xi
  + 0.45\left(\frac{0.45(1 - \xi)}{115} - \frac{3 \cdot 0.006}{50}\right).
\]
This expression is affine in $\xi \in [0, 1]$; its endpoint values are $\frac{18387}{11500000} \approx 0.0015989$ at $\xi = 0$ and $\frac{1306857}{1000250000} \approx 0.0013065$ at $\xi = 1$, both strictly exceeding $0.00126$.

We now discharge both triple types with at least two holes:
\begin{itemize}[nosep]
  \item \textbf{One-arc triple ($i \to j$, isolated vertex $v$):} Write $\pi_1 = \Prob(i \in R_v)$, $\pi_2 = \Prob(j \in L_v)$, $h = h_v(i, j)$, and $z = \pi_1 + \pi_2$. From~\eqref{eq:one-arc-exact} and Lemma~\ref{lem:jaccard-coupling}, $h \le 4\pi_1\pi_2 \le z^2$ and
  \[
    F := \Exp[\Phi_q] = (1 - q/2)z + (q/2)\Prob(\text{same}) \;\ge\; h + (1 - q/2)(z - h).
  \]
  The two transfer charges total $4\varepsilon_1[\pi_1(1-\pi_1) + \pi_2(1-\pi_2)] \le 4\varepsilon_1 z$ and also $\le 2\varepsilon_1$. If $h \le 0.9$, then $h \le \sqrt{0.9}\,z$, so $(1 - q/2)(1 - \sqrt{0.9})z > 0.0128\,z > 4\varepsilon_1 z$ covers both transfer charges and $Ch \le h$. If $0.9 < h \le 0.995$, the required excess over $h$ is at most $2\varepsilon_1 - (1 - C) \cdot 0.9 = \frac{68161}{160040000} < 0.00043$, while by concavity $(1 - q/2)(\sqrt{h} - h)$ exceeds $0.00062 > 0.00043$ at both endpoints $0.9$ and $0.995$. If $h > 0.995$, set $d = a_v/r_v$, $e_1 = 1 - r_v/S_{vi}$, $e_2 = 1 - r_v/S_{vj}$. From $h = 4d(1-d)(1-e_1)(1-e_2) > 0.995$, we obtain $e_1, e_2 < 0.005$ and $d > 0.46$. At pivot $j$, the hole $\{v, i\}$ stays left with probability $1 - \pi_2 \ge (1 - e_2)d > 0.45$, retains positive mass $(1 - e_1)d > 0.45$, and has negative mass at most $e_1 < 0.006$. The rectangle-saving claim supplies $> 0.00126 > 0.00043$.
  \item \textbf{Empty triple ($\{v_0, v_1, v_2\}$, ordered $r_0 \ge r_1 \ge r_2$):} Using the notation $x = r_1/r_0$, $y = r_2/r_1$, $F_{ik} = r_i/(r_i+r_k)$, $D_i = |\eta_i|$, $E_j = 1 - (r_i+r_k)/S_{v_i v_k}$, and $f_i = F_{ij} F_{ik}$ (with $y = 0$ at $r_1 = 0$, $F_{12} = 1/(1+y)$, $E_j = 1$ at $r_i+r_k = 0$), direct expansion gives
  \begin{equation}
  \label{eq:empty-deficit-hand}
    h_i = f_i(1 - D_i^2)(1 - E_j)(1 - E_k), \qquad
    1 - \sum_{i=0}^2 h_i = \frac{2xy}{(1+x)(1+y)(1+xy)} + \sum_{i=0}^2 (f_i - h_i).
  \end{equation}
  The triple pays $C\sum_i h_i + 3\varepsilon_1$. Set $\rho_0 := 1 - \sum_i h_i$. If $\rho_0 \ge 0.00126$, then $C(1 - \rho_0) + 3\varepsilon_1 < 1$ because $C + 3\varepsilon_1 - 1 = \frac{20021}{16004000} \approx 0.0012510 < 0.00126$. Otherwise $\rho_0 < 0.00126$, and~\eqref{eq:empty-deficit-hand} gives $xy/(2(1+xy)) \le \rho_0$, so $xy < 0.0026$. Hence $f_0 \ge 1/(2(1+xy)) > 0.498$, $h_0 > 0.49$, $D_0 < 0.051$, and $E_1, E_2 < 0.0026$ (since $f_0 D_0^2, f_0 E_1, f_0 E_2 \le f_0 - h_0 \le \rho_0$). Credit hole $\{v_0, v_2\}$ at pivot $v_1$ to group $0$. The spin mean on $\{v_1, v_0\}$ has magnitude at most
  \[
    F_{01} D_0 + F_{10} D_1 + E_2 \;\le\; \sqrt{2\rho_0} + E_2 \;<\; 0.054,
  \]
  by Cauchy--Schwarz on $\sum f_i D_i^2 \le \rho_0$ and $F_{01}^2/f_0 + F_{10}^2/f_1 = F_{01}/F_{02} + F_{10}/F_{12} \le 2$ (as $F_{02}, F_{12} \ge 1/2$). By Lemma~\ref{lem:two-spin}, retention probability at $v_1$ is at least $(1 - 0.054)/2 > 0.45$ even if the other spin mean has magnitude $1$. Either retained sign of $C_0$ supplies at least $(1 - E_1)F_{02}(1 - D_0)/2 > 0.45$, and adverse mass is at most $F_{20} + E_1 \le xy/(1+xy) + E_1 < 0.006$. The rectangle-saving claim supplies $> 0.00126 > C + 3\varepsilon_1 - 1$.
\end{itemize}
All non-diagonal, non-endpoint costs are therefore paid, leaving total expected augmented score at least $(2 - C - 2\varepsilon_1)\gamma(G) = \frac{15999983}{16004000}\,\gamma(G) \ge 0$. Inducting on $G[L_v]$ and $G[R_v]$ proves~\eqref{eq:strong-induction} and hence $\beta(G) \le \frac{8000}{12001}\gamma(G)$.
\end{proof}

\section{The \texorpdfstring{$16/25$}{16/25} Refinement and Exact-Integer Verification}
\label{sec:sixteen-twentyfifths}

We now sharpen the transfer inside the directional-square induction of Section~\ref{sec:directional} to prove Theorem~\ref{thm:main-16-25}. Fix the exact rational parameters
\[
  A := \frac{1125}{1000} = \frac{9}{8}, \qquad
  \varepsilon_1 := \frac{47}{1000}, \qquad
  \varepsilon_2 := \frac{53}{1000}, \qquad
  q := 1 + \frac{A}{2} = \frac{25}{16},
\]
so $1/q = 16/25 = 0.64$, $C = (A - \varepsilon_1)^2 / A = \frac{290521}{281250}$, and $2 - C - 2\varepsilon_1 = \frac{491083}{562500} > 0$. Here the discount~\eqref{eq:discount-def} uses $T_{\max} = N$.

\subsection{Two-orientation transfer across directed four-cycles}

For an ordered incidence $p \sim f$, write locally $X := U_p/S_p$, $\rho := U_f/S_p$, $s := S_f/S_p$, and $B := B_{pf} = |(Z(x)\cup Z(y)) \setminus W_p|/S_p$ for $f = \{x, y\}$. By Lemma~\ref{lem:four-cycle-containment}, $P_p \subseteq Z(x) \cup Z(y)$ is disjoint from $(Z(x) \cup Z(y)) \setminus W_p$, giving
\[
  X \ge s \qquad\text{and}\qquad \rho \ge 1 + B.
\]
Define the piecewise-linear cap function
\[
  \psi(x) := \varepsilon_1 \max(1,\; 0.172 + 0.72\,x).
\]
For each unordered opposite-hole pair $\{p, f\}$, designate the direction with $s \ge 1$ as the \emph{first} direction (breaking $s = 1$ deterministically once per pair) and the reversed direction ($s \le 1$) as the \emph{second}. Set
\begin{align}
  g_{pf} &:= \min\!\bigl(A,\; \psi(X) + \varepsilon_2 B / s^2\bigr)
  && \text{(second direction, } s \le 1\text{)}, \label{eq:transfer-dir2} \\
  g_{pf} &:= \min\!\left(A,\; \varepsilon_1 X + \frac{\varepsilon_2 B}{s^2}
    + \min_{(u, v) \in \{(1, 1),\, (0.28, 0.172)\}}
      \varepsilon_1\!\left(\frac{u(1 + B)}{s^2} - \frac{v}{s}\right)\right)
  && \text{(first direction, } s \ge 1\text{)}. \label{eq:transfer-dir1}
\end{align}

\begin{lemma}[Two-orientation transfer inequality]
\label{lem:two-orient-transfer}
For every unordered opposite-hole pair $\{p, f\}$, we have $g_{pf}, g_{fp} \in [\varepsilon_1, A]$ and
\begin{equation}
\label{eq:two-orient-transfer}
  \frac{g_{pf}}{S_p} + \frac{g_{fp}}{S_f}
  \;\le\; \varepsilon_1\!\left(\frac{U_p}{S_p^2} + \frac{U_f}{S_f^2}\right)
  + \varepsilon_2\!\left(\frac{S_p B_{pf}}{S_f^2} + \frac{S_f B_{fp}}{S_p^2}\right).
\end{equation}
\end{lemma}

\begin{proof}
In the second direction ($s \le 1$), $\psi(X) \ge \varepsilon_1$ and $B \ge 0$ give $g_{pf} \ge \varepsilon_1$. In the first direction ($s \ge 1$), observe that
\[
  \min_{(u, v) \in \{(1, 1),\, (0.28, 0.172)\}} \varepsilon_1\!\left(\frac{u(1+B)}{s^2} - \frac{v}{s}\right)
  = \frac{\varepsilon_1(1 + B)}{s^2} - \frac{\psi((1 + B)/s)}{s}.
\]
Because $t \mapsto \varepsilon_1 t - \psi(t)$ is nondecreasing on $[0, \infty)$ and $(1 + B)/s \ge 1/s$, the untruncated value in~\eqref{eq:transfer-dir1} is at least $\varepsilon_1(s + s^{-2} - s^{-1}) \ge \varepsilon_1$ (as $s \ge 1$), so $g_{pf} \ge \varepsilon_1$. Moreover, replacing $1 + B$ by $\rho = U_f/S_p \ge 1 + B$ increases $\varepsilon_1 t - \psi(t)$ at $t = \rho/s = U_f/S_f$, giving
\[
  g_{pf} \;\le\; \varepsilon_1 X + \frac{\varepsilon_2 B_{pf}}{s^2} + \frac{\varepsilon_1 \rho}{s^2} - \frac{\psi(U_f/S_f)}{s}.
\]
Dividing by $S_p$ and adding $\frac{g_{fp}}{S_f} \le \frac{\psi(U_f/S_f)}{S_f} + \frac{\varepsilon_2 B_{fp}}{S_f (S_p/S_f)^2}$ cancels $\psi(U_f/S_f)/S_f$ identically and yields~\eqref{eq:two-orient-transfer}.
\end{proof}

\subsection{Paying the fork-transfer term: complete direction-case analysis}
\label{sec:fork-transfer}

Multiplying~\eqref{eq:two-orient-transfer} by $4$ and summing over all unordered pairs $\{p, f\}$, the $\varepsilon_1$-term is paid exactly as in Section~\ref{sec:hand-proof} (at most $2\varepsilon_1\gamma(G)$ on endpoints, and $\varepsilon_1(1 - t_p^2)$ per incident hole on triples with at least two holes).

For the $\varepsilon_2$-term, fix a hole $f = \{i, k\}$ and an opposite hole $p = \{u, w\} \sim f$ (so $u \in K_{ik}$, $w \in L_{ik}$). By definition of $B_{fp}$, each vertex $j \in (Z(i) \cup Z(k)) \setminus W_p$ contributes $4\varepsilon_2 / S_f^2$ to the sum. Note that $j \notin \{i, k\}$ (since $i, k \in P_p \subseteq W_p$), so $\{i, k, j\}$ is a triple with at least two holes (counted once even if $j$ is missing to both $i$ and $k$). Furthermore, $j \notin W_p$ means $j$ is adjacent to both $u$ and $w$ and does not lie in $P_p$, so $j$ forms a \emph{fork} with $\{u, w\}$: either $j \to u, w$ (common predecessor) or $u, w \to j$ (common successor). We now analyze all four direction cases explicitly.

\paragraph{One-arc triple ($i \to j$, isolated vertex $v$).}
Write $\pi_1 = \Prob(i \in R_v)$, $\pi_2 = \Prob(j \in L_v)$, $d = a_v/r_v$, $e_1 = 1 - r_v/S_{vi}$, and $e_2 = 1 - r_v/S_{vj}$ (taking $e_1 = e_2 = 1$ and arbitrary $d \in [0, 1]$ if $r_v = 0$).
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,nosep]
  \item \emph{Hole $f = \{v, i\}$, third vertex $j$, with $u \in K_{vi}$ ($v \to u \to i$) and $w \in L_{vi}$ ($i \to w \to v$):}
  \begin{itemize}[nosep]
    \item \textbf{Case 1 ($j \to u$ and $j \to w$):} Impossible, because $i \to j \to u \to i$ closes a directed triangle.
    \item \textbf{Case 2 ($u \to j$ and $w \to j$):} Here $v \to u \to j$ places $u \in K_{vi} \cap K_{vj}$ (a common witness, of size $a_v$), while $w \to v$ and $w \to j$ implies $w \notin K_{vj} \cup L_{vj}$, placing $w \in L_{vi} \setminus P_{vj}$ (an exclusive witness of $P_{vi}$, of size at most $S_{vi} - r_v$).
  \end{itemize}
  Hence the number of charged opposite pairs on $f = \{v, i\}$ is at most $a_v(S_{vi} - r_v)$ and also at most $k_{vi}\ell_{vi}$, so its normalized charge before multiplying by $\varepsilon_2$ is at most
  \[
    4\min\bigl\{\max(d, 1 - d)\,e_1(1 - e_1),\; \pi_1(1 - \pi_1)\bigr\}.
  \]
  \item \emph{Hole $f = \{v, j\}$, third vertex $i$, with $u \in K_{vj}$ ($v \to u \to j$) and $w \in L_{vj}$ ($j \to w \to v$):}
  \begin{itemize}[nosep]
    \item \textbf{Case 3 ($u \to i$ and $w \to i$):} Impossible, because $i \to j \to w \to i$ closes a directed triangle.
    \item \textbf{Case 4 ($i \to u$ and $i \to w$):} Here $i \to w \to v$ and $j \to w \to v$ place $w \in L_{vi} \cap L_{vj}$ (a common witness, of size $b_v$), while $v \to u$ and $i \to u$ implies $u \notin P_{vi}$, placing $u \in K_{vj} \setminus P_{vi}$ (an exclusive witness of $P_{vj}$, of size at most $S_{vj} - r_v$).
  \end{itemize}
  Hence the normalized charge on $f = \{v, j\}$ is at most $4\min\{\max(d, 1-d)\,e_2(1-e_2),\, \pi_2(1-\pi_2)\}$.
\end{enumerate}
Summing both holes yields the total one-arc fork-charge bound $\varepsilon_2 \Psi$, where
\begin{equation}
\label{eq:one-arc-fork}
  \Psi := 4\min\bigl\{\max(d, 1-d)\,e_1(1-e_1),\; \pi_1(1-\pi_1)\bigr\}
        + 4\min\bigl\{\max(d, 1-d)\,e_2(1-e_2),\; \pi_2(1-\pi_2)\bigr\}.
\end{equation}

\paragraph{Empty triple ($\{v_0, v_1, v_2\}$).}
Fix hole $f = \{v_i, v_k\}$ with third vertex $v_j$, and take $u \in K_{v_i v_k}$ ($v_i \to u \to v_k$) and $w \in L_{v_i v_k}$ ($v_k \to w \to v_i$). A vertex $x$ in group $C_i$ is \emph{positive} if $v_i \to x \to \{v_j, v_k\}$ (size $a_i$) and \emph{negative} if $\{v_j, v_k\} \to x \to v_i$ (size $b_i$), with signed bias $\eta_i = (a_i - b_i)/r_i$ and $D_i = |\eta_i|$. Since $v_j \notin W_{\{u, w\}}$ requires $v_j$ to be adjacent to both $u, w$ in the same direction:
\begin{itemize}[nosep]
  \item \textbf{Common successor ($u \to v_j$ and $w \to v_j$):} $u$ has $v_i \to u \to \{v_k, v_j\}$ (positive in $C_i$) and $w$ has $v_k \to w \to \{v_i, v_j\}$ (positive in $C_k$), giving exactly $a_i a_k$ pairs.
  \item \textbf{Common predecessor ($v_j \to u$ and $v_j \to w$):} $u$ has $\{v_i, v_j\} \to u \to v_k$ (negative in $C_k$) and $w$ has $\{v_k, v_j\} \to w \to v_i$ (negative in $C_i$), giving exactly $b_i b_k$ pairs.
\end{itemize}
All other pairs either have an endpoint non-adjacent to $v_j$ (so $v_j \in W_{\{u,w\}}$) or have $v_j$ separating $u$ and $w$ (so $v_j \in P_{\{u,w\}} \subseteq W_{\{u,w\}}$). Since $a_i a_k + b_i b_k = \frac{1}{2} r_i r_k (1 + \eta_i \eta_k)$, the exact normalized fork charge on $\{v_i, v_k\}$ at $v_j$ is $\varepsilon_2 \Psi_j$, where
\begin{equation}
\label{eq:empty-fork}
  \Psi_j := \frac{4(a_i a_k + b_i b_k)}{S_{v_i v_k}^2}
  = 2 F_{ik} F_{ki} (1 + \eta_i \eta_k)(1 - E_j)^2.
\end{equation}
Under the same sign convention, positive members of $C_i$ and negative members of $C_k$ lie in $K_{v_i v_k}$, while negative members of $C_i$ and positive members of $C_k$ lie in $L_{v_i v_k}$, so $C_i \cup C_k$ contributes $(1 - E_j)(F_{ik}\eta_i - F_{ki}\eta_k)$ to the spin mean $t_{v_i v_k}$. Thus same signs on $(\eta_i, \eta_k)$ give the larger fork factor $1 + D_i D_k$ and smaller spin-mean contribution $|F_{ik} D_i - F_{ki} D_k|$, whereas opposite signs give the smaller fork factor $1 - D_i D_k$ and larger spin-mean contribution $F_{ik} D_i + F_{ki} D_k$. Because $(\operatorname{sgn}\eta_0\eta_1)(\operatorname{sgn}\eta_1\eta_2)(\operatorname{sgn}\eta_2\eta_0) = +1$, the $3$-bit mask indicating which pairs $\{i, k\}$ have opposite signs takes precisely the four even-parity values $\{0, 3, 5, 6\}$.

\subsection{Combined savings function and the two certified inequalities}
\label{sec:two-certified}

Relative to the upper cross cost $C h_v$ in~\eqref{eq:cross-cost-exact}, we use two options for harvesting product savings from $z_{pf} = A - g_{pf}$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,nosep]
  \item \textbf{Split option ($L$):} Apply $2 z_{vi, f} z_{vj, f} \le z_{vi, f}^2 + z_{vj, f}^2$, assigning weight $\omega := h_v / 2$ to each incident hole $p$ with per-entry saving $L(g_{pf}) := ((A - \varepsilon_1)^2 - (A - g_{pf})^2)/A$.
  \item \textbf{Single-hole option ($L^\star$):} When crediting \emph{only one} of the two incident holes of a witness group, bound the other factor by $A - \varepsilon_1$ and assign weight $\omega := h_v/2$ with per-entry saving $L^\star(g_{pf}) := 2(A - \varepsilon_1)(g_{pf} - \varepsilon_1)/A$, accounting for the entire group without double-counting.
\end{enumerate}
At the clip $g_{pf} = A$, both $L(A) = C$ and $L^\star(A) = 2(A-\varepsilon_1)^2/A \ge C$ are bounded below by $C$.

Fix the $15$ positive rational step parameters
\[
  \mathcal{T}_0 := \frac{1}{1000}\{60, 120, 180, 230, 280, 320, 360, 400, 450, 500, 600, 750, 1000, 1500, 3000\}.
\]
Given parent data $(X, \theta)$ and $\tau \in \mathcal{T}_0$, set $c(X, \theta, \tau) := \min(1,\, \sqrt{1 + \tau(X + \theta)} - 1) \in [0, 1]$, which satisfies $c(2 + c)/(X + \theta) \le \tau$. For $\theta \in \{1, 3/4, 3/5, 11/20\}$, $\mathcal{L} \in \{L, L^\star\}$, and arguments $\omega, M_+, M_- \ge 0$, define the combined savings function \emph{including the scaling parameter $\lambda \in [0, 1]$}:
\begin{equation}
\label{eq:savings-16-25}
\begin{split}
  \calS_{\theta, \mathcal{L}}(\omega, M_+, M_-)
  := \sup_{0 \le \lambda \le 1} \max\Biggl(0,\; \max_{\tau \in \mathcal{T}_0}\Biggl[
    &\inf_{(X, s, B, g)}\!\left(
      \omega\,\mathcal{L}(g) + \lambda M_+\,\frac{c(X, \theta, \tau)\bigl(2 - c(X, \theta, \tau)\bigr)}{X + \theta + B}
    \right) \\
    &- \lambda \tau M_-
  \Biggr]\Biggr),
\end{split}
\end{equation}
where the infimum runs over all admissible real tuples $(X, s, B, g)$ satisfying $X \ge s > 0$, $B \ge 0$, and either~\eqref{eq:transfer-dir2} ($s \le 1$) or~\eqref{eq:transfer-dir1} ($s \ge 1$), and $\calS_{\theta, \mathcal{L}}(0, M_+, M_-) := 0$.

By Lemma~\ref{lem:rect-avg} and~\eqref{eq:cross-cost-exact}, whenever $M_+ = m M_{+,0}$ and $M_- = m M_{-,0}$ with $m \le \Prob(\mathcal{E})$, the actual cross-term reduction plus expected child discount is at least $\calS_{\theta, \mathcal{L}}(\omega, M_+, M_-)$. Explicitly carrying $\sup_{0 \le \lambda \le 1}$ in~\eqref{eq:savings-16-25} is essential for interval certification: if a box has true retention probability $m_{\mathrm{true}} \in [m_{\mathrm{lo}}, m_{\mathrm{hi}}]$ and conditional bounds $M_{+,0} \ge R_{\mathrm{lo}}$, $M_{-,0} \le T_{\mathrm{hi}}$, then choosing $\lambda := m_{\mathrm{lo}} / m_{\mathrm{true}} \in [0, 1]$ (or $\lambda = 0$ if $m_{\mathrm{lo}} = 0$) in~\eqref{eq:savings-16-25} certifies the lower bound at $(\omega, m_{\mathrm{lo}} R_{\mathrm{lo}}, m_{\mathrm{lo}} T_{\mathrm{hi}})$ simultaneously at every point of the box, even when the tentative child bracket is negative. Note also that for ordinary $L$, every affine slope in $\omega$ lies in $[0, C]$, so $C\omega - \calS_{\theta, L}(\omega, M_+, M_-)$ is nondecreasing in $\omega$.

\paragraph{Inequality 1 (5-variable one-arc inequality).}
For $(d, e_1, e_2, \alpha, \beta_0) \in [0, 1]^5$, let $\pi_1 = (1-e_1)d + e_1\alpha$, $\pi_2 = (1-e_2)(1-d) + e_2\beta_0$, $h = 4d(1-d)(1-e_1)(1-e_2)$, and $J_0 = J(1-e_1, 1-e_2)$ where $J(u, v) = uv/(u+v-uv)$ ($J(0,0)=0$). By Lemma~\ref{lem:two-spin},
\[
  F = \pi_1 + \pi_2 - q\pi_1\pi_2 + q J_0\bigl[(1-d)\pi_1(1-\pi_2) + d(1-\pi_1)\pi_2\bigr].
\]
Set $(M_{+,1}, M_{-,1}) = (1-\pi_2)((1-e_1)d,\, e_1)$ and $(M_{+,2}, M_{-,2}) = (1-\pi_1)((1-e_2)(1-d),\, e_2)$. At pivot $j$, $\{v, i\}$ loses the entire negative common group of relative size $(1-e_1)(1-d)$, so $\theta_1 = 3/4$ is admissible whenever $(1-e_1)(1-d) \ge 1/4$ (otherwise $\theta_1 = 1$); symmetrically at pivot $i$, $\theta_2 = 3/4$ whenever $(1-e_2)d \ge 1/4$ (otherwise $\theta_2 = 1$). The one-arc inequality on $[0, 1]^5$ is
\begin{equation}
\label{eq:one-arc-16-25}
  F + \calS_{\theta_1, L}(h/2, M_{+,1}, M_{-,1}) + \calS_{\theta_2, L}(h/2, M_{+,2}, M_{-,2})
  \;\ge\; C h + 4\varepsilon_1\bigl[\pi_1(1-\pi_1) + \pi_2(1-\pi_2)\bigr] + \varepsilon_2 \Psi.
\end{equation}
When $z = \pi_1 + \pi_2 \le 1/4$, using $F \ge z - qz^2/4$, $h \le z^2$, $\Psi \le 4z$, and $C \le A$ yields~\eqref{eq:one-arc-16-25} analytically without savings since $4(\varepsilon_1 + \varepsilon_2) + (q/4 + A)/4 = \frac{997}{1280} \approx 0.7789 < 1$.

\paragraph{Inequality 2 (8-variable empty-triple inequality).}
For $(x, y, D_0, D_1, D_2, E_0, E_1, E_2) \in [0, 1]^8$ (with the conventions of~\eqref{eq:empty-deficit-hand}, noting $r_0 = 0$ is trivial since $3\varepsilon_1 < 1$) and each sign mask in $\{0, 3, 5, 6\}$, put $d_j := |F_{ik}\eta_i - F_{ki}\eta_k|$ on the hole $\{v_i, v_k\}$ opposite $v_j$, giving
\[
  \ell_j := \bigl((1 - E_j)d_j - E_j\bigr)_+ \;\le\; |t_{v_i v_k}| \;\le\; u_j := \min(1,\, d_j + E_j).
\]
For each pivot $j \in \{0, 1, 2\}$, let $i < k$ be the other two indices and credit the child $\{v_i, v_k\}$ at pivot $v_j$ solely to group $i$. Define
\begin{align}
  J_j &:= J\bigl((1-E_k)F_{ji},\; (1-E_i)F_{jk}\bigr), \nonumber \\
  m_j &:= \max\!\Bigl\{J_j,\; \tfrac{1}{2}\bigl[1 - u_i u_k + J_j\bigl(1 - u_i u_k - D_j(u_i + u_k)\bigr)_+\bigr]\Bigr\}, \nonumber \\
  \nu_j &:= \min\!\Bigl(1,\; \frac{u_i + u_k}{2 m_j}\Bigr), \label{eq:empty-16-25-defs} \\
  M_{+, j} &:= m_j\,\frac{(1 - E_j)F_{ik}(1 - D_i\nu_j)}{2}, \nonumber \\
  M_{-, j} &:= m_j\,\frac{(1 - E_j)F_{ki}(1 + D_k\nu_j) + E_j(1 + \nu_j)}{2} \nonumber
\end{align}
(taking zero saving if $m_j = 0$). Here the factor $(1 + \nu_j)/2$ on the exclusive witnesses $E_j$ holds without independence: each exclusive witness has a fixed path orientation through $\{v_i, v_k\}$ before the cut, whereas the orientation of $\{v_i, v_k\}$ in Lemma~\ref{lem:rect-avg} reverses when the common side switches, so each exclusive witness can be adverse on at most one of the two common sides, which occurs with conditional probability at most $(1 + \nu_j)/2$. Since either deleted sign of $C_i$ has relative size at least $\mu_j/2$ where $\mu_j := (1 - E_j)F_{ik}(1 - D_i)$, we may select $\theta_j = 11/20$ if $\mu_j \ge 9/10$, $\theta_j = 3/5$ if $\mu_j \ge 4/5$, $\theta_j = 3/4$ if $\mu_j \ge 1/2$, and $\theta_j = 1$ otherwise. Let $S_{\mathrm{split}}$ sum $\calS_{\theta_j, L}(h_i/2, M_{+,j}, M_{-,j})$ over $j \in \{0, 1, 2\}$, and let $S_{\mathrm{single}}$ sum over $j \in \{0, 1\}$ only, using $\mathcal{L} = L^\star$ when $\theta_j < 1$ and $L$ otherwise; in $S_{\mathrm{single}}$, pivot $j = 0$ uses group $i = 1$ and pivot $j = 1$ uses group $i = 0$, so no group is used twice. The empty-triple inequality on $[0, 1]^8$ (for all four sign masks $\{0, 3, 5, 6\}$) is
\begin{equation}
\label{eq:empty-16-25}
  1 + \max(S_{\mathrm{split}},\, S_{\mathrm{single}})
  \;\ge\; C\sum_{i=0}^2 h_i + \varepsilon_1 \sum_{j=0}^2 (1 - \ell_j^2) + \varepsilon_2 \sum_{j=0}^2 \Psi_j.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main-16-25}]
Combining~\eqref{eq:triple-decomp}, Lemma~\ref{lem:fork-bound}, \eqref{eq:net-path-cost}, Lemma~\ref{lem:directional-square}, Lemma~\ref{lem:two-orient-transfer}, and the certified inequalities~\eqref{eq:one-arc-16-25} and~\eqref{eq:empty-16-25} (verified in Section~\ref{sec:verify-16-25}) shows that
\[
  \sum_{v \in V} \Exp\bigl[\mathrm{Score}_{25/16}^{\Delta}(v; L_v, R_v)\bigr]
  \;\ge\; (2 - C - 2\varepsilon_1)\gamma(G)
  \;=\; \frac{491083}{562500}\,\gamma(G) \;\ge\; 0.
\]
Hence every nonempty $G$ has a pivot $v$ and realization with nonnegative augmented score, completing the induction for~\eqref{eq:strong-induction} and proving $\beta(G) \le \frac{16}{25}\gamma(G)$.

For arbitrary nonnegative real vertex weights $w : V(G) \to \mathbb{R}_{\ge 0}$, first take integer weights $w(v) \in \mathbb{Z}_{\ge 0}$. Replace each vertex $v$ with $w(v) > 0$ by a transitive tournament $T_{w(v)}$ (omitting zero-weight vertices); the blow-up $G[T_{w(v)}]$ is triangle-free with $\gamma(G[T_{w(v)}]) = \sum_{\{u, v\}\text{ hole}} w(u)w(v)$. Fix an optimal ordering $\sigma$ of $G[T_{w(v)}]$ and sample one clone uniformly and independently per positive-weight cell; the expected weighted backward-arc sum of the induced ordering equals the number of backward cross-arcs of $\sigma$, at most $\beta(G[T_{w(v)}]) \le \frac{16}{25}\gamma(G[T_{w(v)}])$. Homogeneous scaling gives rational weights, and continuity of the minimum of finitely many multilinear polynomials extends the inequality to all $w \in \mathbb{R}_{\ge 0}^{V(G)}$.
\end{proof}

\subsection{Exact-integer certification, numerical ceiling, and finite-graph replay}
\label{sec:verify-16-25}

Inequalities~\eqref{eq:one-arc-16-25} and~\eqref{eq:empty-16-25} are certified by a single deterministic exact-integer verifier, \texttt{verify/\allowbreak verify\_\allowbreak 16\_25\_\allowbreak certificate.py} (standard library Python + C++17 compiled with \texttt{-O3 -pthread -ftrapv} for signed overflow trapping, zero floating-point operations, and zero acceptance tolerance).

\paragraph{Eliminating the incidence parameters $(X, s, B, g)$.}
In exact Python integer arithmetic at scale $M_{\mathrm{int}} := 2^{24}$ and bin resolution $H_0 = 100$ per unit of $X$, the clipped value $g = A$ contributes constant $C$ with zero slope; for $1000g \in [z, z+1)$ ($47 \le z < 1125$) and $X \in [(i-1)/H_0, i/H_0]$, the script computes a conservative upper bound on $B$ across both branches~\eqref{eq:transfer-dir2}--\eqref{eq:transfer-dir1} (stopping only once both the $s \le 1$ linear cap and the $s \ge 1$ necessary condition $z + 1 \ge \varepsilon_1(X_- - 1/4)$ fail, asserted by \texttt{len(den) < lim}). Lower-bounding $c(X_-, \theta, \tau)$ by integer square root, rounding the intercept $\mathcal{L}(z/1000)$ and positive slope downward, and taking the minimum over all bins and the clip produces $7 \times 15 = 105$ concave nondecreasing piecewise-linear minorant rows evaluated at knots $k/32$ ($0 \le k \le 256$), corresponding to the $7$ pairs $(1, L)$, $(3/4, L)$, $(3/4, L^\star)$, $(3/5, L)$, $(3/5, L^\star)$, $(11/20, L)$, $(11/20, L^\star)$. Linear chords between rounded-down knots remain valid lower bounds, and the final knot holds for $R/\omega > 8$. The canonical JSON serialization of this exact $105 \times 258$ integer table has SHA-256 digest
\[
  \texttt{a9819208538ea3f98885aa463188a6d439c7b3ab7cac0a1403c41f9381c451e0}.
\]

\paragraph{Dyadic box subdivision.}
All box arithmetic uses $64$-bit signed integers (\texttt{int64\_t}) with outward floor/ceiling rounding (\texttt{down}, \texttt{up}, \texttt{divlo}, \texttt{divhi}) and \texttt{-ftrapv} overflow trapping (largest intermediate products are $\approx 2 \cdot 10^{15} \ll 2^{63}$). In~\eqref{eq:one-arc-16-25}, an upper bound on $h$ enters both cost and ordinary savings (valid by the $C$-Lipschitz property noted above); in~\eqref{eq:empty-16-25}, Eq.~\eqref{eq:empty-deficit-hand} lower-bounds $1 - \sum h_i$ while lower bounds on $h_i$ enter $\calS_{\theta, \mathcal{L}}$, and all four sign masks $\{0, 3, 5, 6\}$ are evaluated. Starting from the closed unit cubes $[0, 1]^5$ and $[0, 1]^8$, any box with negative lower bound is split at an integer midpoint and \emph{both} closed halves are exhausted; any unsplittable negative leaf aborts the process. Table~\ref{tab:cert-16-25} records the completed certification counts.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lrrr@{}}
\toprule
Certified inequality & Dimension & Nodes visited & Max depth \\
\midrule
Eq.~\eqref{eq:one-arc-16-25} (one-arc triple) & $5$ & $113{,}225$ & $26$ \\
Eq.~\eqref{eq:empty-16-25} (empty triple) & $8$ & $113{,}047{,}553$ & $68$ \\
\bottomrule
\end{tabular}
\caption{Exact-integer (\texttt{int64\_t}, $M_{\mathrm{int}} = 2^{24}$, \texttt{-ftrapv}, zero floating-point) dyadic subdivision certification of Theorem~\ref{thm:main-16-25} at $A = 9/8$, $\varepsilon_1 = 47/1000$, $\varepsilon_2 = 53/1000$ ($q = 25/16$).}
\label{tab:cert-16-25}
\end{table}

\begin{remark}[Numerical ceiling and smaller future formalization targets]
\label{rem:ceiling-16-25}
With the fixed transfer shape~\eqref{eq:transfer-dir2}--\eqref{eq:transfer-dir1} and discrete lists of $\theta$ and $\tau$ used here, numerical scans over $(\varepsilon_1, \varepsilon_2)$ indicate that the minimum slack of~\eqref{eq:empty-16-25} (approximately $+0.0028$ at $A = 1.125$) crosses zero near $A \approx 1.128$, corresponding to a feedback coefficient of roughly $0.6394$. Thus further computation on this exact parameterization cannot reach $0.639$. Conversely, slightly weakening the target dramatically reduces tree size: for example, at $q = 39/25$ ($\beta \le \frac{25}{39}\gamma \approx 0.64103\gamma$, $A = 1.120$, $\varepsilon_1 = 0.045$, $\varepsilon_2 = 0.055$) the exact-integer verifier uses $96{,}711$ and $20{,}630{,}725$ nodes, and weaker prices such as $100/153 \approx 0.65359$ require under $10^5$ boxes in numerical trials, making them far more practical targets for future internal Lean kernel verification.
\end{remark}

\paragraph{Exact rational finite-graph audit.}
As an independent sanity check on every identity and inequality of Sections~\ref{sec:two-thirds}--\ref{sec:sixteen-twentyfifths} (not a dependency of the proofs), \texttt{verify/verify\_finite\_graphs.py} evaluates the exact rational potential~\eqref{eq:discount-def}, two-spin probabilities~\eqref{eq:two-spin}, fork-pivot bound~\eqref{eq:fork-bound}, directional square~\eqref{eq:directional-square}, transfer inequality~\eqref{eq:two-orient-transfer}, per-triple bounds, total expected scores, and exact subset-DP $\beta(G)$ ($n \le 16$) across all $6{,}941$ nonempty isomorphism classes of triangle-free oriented graphs of order $n \le 6$ ($1 + 2 + 6 + 32 + 317 + 6{,}583 = 6{,}941$ classes; $873{,}927$ total permutation-and-coin multiplicities; see Table~\ref{tab:small-audit}) for all three schemes ($2/3$, $8000/12001$, and $16/25$). Positive fork losses occur $6$ times at $n = 5$ and $548$ times at $n = 6$, confirming that witness loss genuinely occurs at fork pivots. On the larger structured graphs at the $16/25$ parameters, the exact expected augmented induction scores are $2827/45$ on $J_{16}$ (discount $0$), $19174133/85680$ on $G_{24}$ (discount $1/4$), and $346202335616431101187947540901 / 1359555170557732948572072300$ on $G_{28}$ (discount $33831718344001/42092676852226$).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Order $n$ & Isomorphism classes & Perms.\ incl.\ coin multiplicities & Positive fork losses \\
\midrule
$1$ & $1$ & $1$ & $0$ \\
$2$ & $2$ & $6$ & $0$ \\
$3$ & $6$ & $42$ & $0$ \\
$4$ & $32$ & $516$ & $0$ \\
$5$ & $317$ & $13{,}592$ & $6$ \\
$6$ & $6{,}583$ & $859{,}770$ & $548$ \\
\midrule
Total ($1 \le n \le 6$) & $6{,}941$ & $873{,}927$ & $554$ \\
\bottomrule
\end{tabular}
\caption{Exact rational verification (\texttt{verify\_finite\_graphs.py}) across all $6{,}941$ nonempty isomorphism classes of triangle-free oriented graphs through order $6$ for the $2/3$, $8000/12001$, and $16/25$ frameworks.}
\label{tab:small-audit}
\end{table}

\section{Proof of Theorem~\ref{thm:main-seven-cell}: Half Bound for Seven-Cell Templates}
\label{sec:seven-cell}

We now prove Theorem~\ref{thm:main-seven-cell} via a structural reduction to saturated, strongly connected, module-free templates followed by an exact-integer cone certification over all $14$ such templates of order at most $7$.

\subsection{Structural reduction}

We prove the weighted template statement by strong induction on the template order $k \in \{2, \dots, 7\}$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,nosep]
  \item \textbf{Saturation:} While there exists a missing pair $\{u, v\}$ in $\Gamma$ that can be oriented as $u \to v$ without creating a directed triangle, add that arc. Deleting arcs can only decrease $\Eback(w)$ and increase $H(w)$ for any fixed ordered partition, so a partition with $H(w) \ge 2\Eback(w)$ in the saturated template succeeds in $\Gamma$. Saturation means that every missing pair $\{u, v\}$ has at least one directed $2$-path in each direction ($k_{uv} \ge 1$ and $\ell_{uv} \ge 1$). (See also~\cite{OpenMathAgents294946} for an independent Lean~4 formalization of the saturation step.)
  \item \textbf{Strong connectivity:} If $\Gamma$ is not strongly connected, then a topological cut between strong components yields a proper $2$-part ordered partition with $\Eback(w) = 0 \le \frac{1}{2}H(w)$.
  \item \textbf{Module contraction:} A proper subset $M \subsetneq V(\Gamma)$ with $|M| \ge 2$ is a \emph{module} if every vertex $x \in V(\Gamma) \setminus M$ has identical adjacency to all vertices of $M$ (all $x \to M$, all $M \to x$, or all missing to $M$). If $\Gamma$ has a proper nontrivial module $M$, contract $M$ to a single vertex of weight $\sum_{v \in M} w_v$. The quotient $\Gamma / M$ is isomorphic to an induced subgraph of $\Gamma$ (selecting one representative of $M$), hence triangle-free on strictly fewer vertices ($2 \le |\Gamma/M| < k$). By induction, $\Gamma / M$ admits a $2$- or $3$-part ordered partition with $H \ge 2\Eback$, which lifts to $\Gamma$ (placing all of $M$ in the same part) with the exact same crossing holes and backward arcs.
\end{enumerate}
Thus it suffices to certify all \emph{reduced} templates: triangle-free oriented graphs on $3 \le k \le 7$ vertices that are saturated, strongly connected, and have no proper nontrivial module. (For $k = 2$, every oriented graph has a free $2$-part cut.)

Once the weighted template statement is established, consider $G = \Gamma[G_1, \dots, G_k]$ with arbitrary intercell arc deletions. Let $w_i = |V(G_i)| > 0$ (omitting empty cells). Apply the theorem to the filled template $\Gamma$ with weights $w_i$, obtaining an ordered partition of the cells into $2$ or $3$ nonempty parts with $H(w) \ge 2\Eback(w)$. Recursing on the induced templates inside each part until individual cells remain yields a linear ordering of the cells whose intercell backward arcs number at most $\frac{1}{2}$ times the intercell missing pairs of $\Gamma[G_1, \dots, G_k]$; deleting intercell arcs can only reduce backward arcs and increase missing pairs. Ordering each $G_i$ optimally inside its cell gives $\beta(G) \le \sum_i \beta(G_i) + \frac{1}{2}\gamma_{\mathrm{ext}}(G)$, and iterating from singletons proves $\beta(G) \le \frac{1}{2}\gamma(G)$.

\subsection{Exact-integer census and cone certification}

The companion script \texttt{verify/verify\_seven\_cell\_half.py} executes the finite census and exact-integer cone proof with zero external Python dependencies and zero floating-point arithmetic:
\begin{itemize}[nosep]
  \item \textbf{Exact template census:} Starting from $n = 1$, each canonical representative is extended by an out-set $O$ and an in-set disjoint from $O \cup \bigcup_{u \in O} N^+(u)$ (precisely digon- and triangle-freeness). At $n = 7$, any old hole lacking a $2$-path in a given direction must receive a $2$-path through the seventh vertex, forcing those incidences prior to enumeration. Canonical forms minimize the reordered adjacency tuple over permutations within $(\deg^+, \deg^-)$ color classes. The census reproduces the exact counts $(1, 2, 6, 32, 317, 6583)$ for $n = 1, \dots, 6$ and yields precisely $14$ reduced templates through order $7$: $1$ at order $4$ ($\vec{C}_4$), $0$ at orders $3$ and $5$, $2$ at order $6$, and $11$ at order $7$.
  \item \textbf{Cone decomposition and pure-integer leaf verification:} For any ordered $2$- or $3$-part labeling $L$ of a reduced template $\Gamma$, define the symmetric integer matrix $M_L$ with zero diagonal and off-diagonal entry $+1$ for a crossing hole, $-2$ for a backward arc, and $0$ otherwise, so the cut score $H(w) - 2\Eback(w)$ equals $\frac{1}{2} w^{\mathsf{T}} M_L w$. Partitioning $\mathbb{R}_{>0}^k$ into the $k!$ sorted weight cones $\{w_{\pi(1)} \ge \dots \ge w_{\pi(k)} \ge 0\}$, each cone is generated by the $k$ prefix indicator vectors $r_1, \dots, r_k \in \{0, 1\}^k$ (via telescoping differences $w = \sum_j (w_{\pi(j)} - w_{\pi(j+1)}) r_j$). On a cone with generator matrix $R = [r_1, \dots, r_k]$, if $R^{\mathsf{T}} M_L R$ is entrywise nonnegative for a single labeling $L$, or if $R^{\mathsf{T}}(M_{L_1} + M_{L_2})R$ is entrywise nonnegative for a pair $(L_1, L_2)$, then $\max(w^{\mathsf{T}} M_{L_1} w, w^{\mathsf{T}} M_{L_2} w) \ge 0$ everywhere on the cone. Otherwise, replacing $r_i$ by $r_i + r_j$ in one child and $r_j$ by $r_i + r_j$ in the other partitions the cone according to which coordinate is smaller. A C++17 helper finds a certificate tree for every cone, and a completely independent pure-Python arbitrary-precision integer checker reconstructs every matrix directly from the digraph arcs and verifies $r_a^{\mathsf{T}} C r_b \ge 0$ for all generator pairs at every leaf.
\end{itemize}

Table~\ref{tab:seven-cell} summarizes the completed certificate: all $14$ reduced templates and all $56{,}904$ initial sorted cones pass with $58{,}620$ total nodes ($56{,}178$ single-labeling leaves and $1{,}584$ pair-labeling leaves, maximum depth $8$; cross-checked by the binary-tree identity $2(56178 + 1584) - 56904 = 58620$). This completes the proof of Theorem~\ref{thm:main-seven-cell}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Order $k$ & Reduced templates & Initial cones ($k!$ each) & Total nodes & Single / pair leaves & Max depth \\
\midrule
$4$ & $1$ & $24$ & $24$ & $24$ / $0$ & $0$ \\
$6$ & $2$ & $1{,}440$ & $1{,}480$ & $1{,}410$ / $50$ & $2$ \\
$7$ & $11$ & $55{,}440$ & $57{,}116$ & $54{,}744$ / $1{,}534$ & $8$ \\
\midrule
Total & $14$ & $56{,}904$ & $58{,}620$ & $56{,}178$ / $1{,}584$ & $8$ \\
\bottomrule
\end{tabular}
\caption{Exact-integer certification (\texttt{verify\_seven\_cell\_half.py}) of Theorem~\ref{thm:main-seven-cell} across all $14$ reduced templates through order $7$ (no reduced templates exist at orders $3$ or $5$).}
\label{tab:seven-cell}
\end{table}

\section{Proof of Theorem~\ref{thm:main-obstruction} and Extremal Cut Families}
\label{sec:obstruction}

We now prove both parts of Theorem~\ref{thm:main-obstruction} and summarize exact cut ratios across our testbed of extremal triangle-free oriented graphs.

\subsection{Exact singleton-anchored ratio on iterated directed four-cycles}

Recall $J_1 = K_1$ and $J_{4s} = \vec{C}_4[J_s]$ for $s = 4^k$ ($k \ge 0$), with $d = (s-1)/3$ and $g = (s^2-1)/15$. Peng and Wu~\cite{PW2026css} previously analyzed $J_{16}$ ($s = 4$) and obtained $Q_1(J_{16}) = 30/17$. We establish the exact closed form for all $k \ge 0$.

\begin{proof}[Proof of Theorem~\ref{thm:main-obstruction}(a)]
By induction on $k$, $3 \mid (4^k - 1)$ and $15 \mid (4^{2k} - 1)$, so $d, g \in \mathbb{Z}_{\ge 0}$, and $J_s$ is vertex-transitive with in-degree, out-degree, and missing degree all equal to $d$, giving $\gamma(J_s) = sd/2$. A uniform random transversal across the four $J_s$ cells of $J_{4s}$ shows that any linear ordering of $J_{4s}$ incurs at least $s^2$ backward cross-arcs (each of the $s^4$ directed $4$-cycles needs a backward arc and each cross-arc lies in $s^2$ of them), while ordering the four cells consecutively around $\vec{C}_4$ attains $s^2$ cross-arcs; inducting on the cells gives $\beta(J_{4s}) = \frac{1}{2}\gamma(J_{4s})$.

\emph{Step 1: Binary-cut bound ($H \le 2\Eback$ on $J_s$, and $Q_2(J_{4s}) = 2$).}
We prove by induction on $k$ that every two-part labeling $V(J_s) = L \sqcup R$ satisfies $2\Eback(L, R) - H(L, R) \ge 0$. For $J_1$ this is trivial. In $J_{4s}$, the \emph{external} (intercell) score $2\Eback^{\mathrm{ext}} - H^{\mathrm{ext}}$ equals $s^2$ times its mean over a uniform transversal of the four cells. On a single $\vec{C}_4$, a constant labeling scores $0$, while any nonconstant labeling has at least one descent ($\Eback \ge 1$) and at most two crossing holes ($H \le 2$), hence $2\Eback - H \ge 0$. Adding all four nonnegative internal scores (by induction) gives $2\Eback - H \ge 0$ on $J_{4s}$. Placing two consecutive whole cells on each side attains equality (and strong connectivity forbids zero-cost proper cuts), proving $Q_2(J_{4s}) = 2$.

\emph{Step 2: Singleton-anchored bound ($H \le 2\Eback$ on every singleton-anchored placement of $J_s$).}
We next verify by induction on $k$ that every singleton-middle vertex-anchored placement $(L, \{v\}, R)$ of $J_s$ also satisfies $H \le 2\Eback$. For $J_1$ this is trivial ($H = \Eback = 0$). In $J_{4m}$ with pivot $v$ in cell $A$ and cyclic cells $A \to B \to C \to D \to A$, cell $B$ is forced into $R$ and cell $D$ into $L$; every vertex of $C$ incurs $m$ external backward arcs whichever side it chooses, giving $\Eback^{\mathrm{ext}} = m^2$, while the external crossing holes consist of $m^2$ holes between $B$ and $D$ plus at most $m^2$ holes between $A$ and $C$, giving $H^{\mathrm{ext}} \le 2m^2 = 2\Eback^{\mathrm{ext}}$. Inside $A$ the anchored bound $H_A \le 2\Eback^A$ holds by induction, inside $C$ the binary bound $H_C \le 2\Eback^C$ holds by Step~1, and $B, D$ are constant (contributing $0$). Summing yields $H \le 2\Eback$ for every singleton-anchored placement of $J_{4m}$.

\emph{Step 3: Unsplit baseline inside $J_s$.}
For any pivot $v \in V(J_s)$, its opposite cells at the $k$ recursive levels have sizes $m = s/4, s/16, \dots, 1$, forming $Z(v)$ as pairwise anticomplete blocks with $\sum m = d$ and $\sum m^2 = g$. By the same level decomposition, the holes between $N^-(v)$ and $N^+(v)$ number $g$, every vertex in an opposite block of size $m$ has $k_{vu} = \ell_{vu} = m$, and the one-arc triples in $J_s$ number $s \sum_m m(m-1)/3 = s(g - d)/3$. Placing all of $Z(v)$ on one side of $v$ incurs backward cost $g$ and crossing holes
\[
  H_0 = g + d + \frac{g - d}{3} = \frac{4g + 2d}{3},
\]
since by vertex transitivity the holes between $Z(v)$ and one forced side number $(g - d)/3$ (counting each one-arc triple at the appropriate endpoint of its arc).

\emph{Step 4: Exact optimization on $J_{4s}$.}
Anchor at $v$ in cell $A$ of $J_{4s}$ ($J_4 = \vec{C}_4$ gives $Q_1(J_4) = 2$ directly, so assume $s \ge 4$). Cells $B$ and $D$ are forced into $R$ and $L$, respectively. Reversing all arcs preserves $J_{4s}$, so we may assume that within $A \setminus \{v\}$ (size $s - 1 = 3d$), the smaller side has $d + b$ vertices and the larger side has $2d - b$ vertices, with $0 \le b \le d/2$. Let $z \in [0, s]$ be the number of vertices of $C$ placed on the larger side (and $s - z$ on the smaller side). Across the four cells, $\Eback^{\mathrm{ext}} = s^2$ identically, and counting the $s^2$ holes between $B$ and $D$, the $s$ holes joining the pivot $v$ itself to $C$, and the remaining crossing holes between $A \setminus \{v\}$ and $C$ gives
\begin{equation}
\label{eq:J4s-Hext}
  H_{\mathrm{ext}}
  = s^2 + s + (2d - b)(s - z) + (d + b)z
  = 2s^2 - sd - sb - (d - 2b)z.
\end{equation}
Setting $b = z = 0$ places all of $Z(v) \cap A$ on one side and all of $C$ on the opposite side, yielding $H = 2s^2 - sd + H_0$ and $\Eback = s^2 + g$, which attains
\[
  q_* := \frac{2s^2 - sd + (4g + 2d)/3}{s^2 + g} = \frac{79s^2 + 25s - 14}{48s^2 - 3}.
\]
Direct algebra gives $q_* - \frac{79}{48} = (400s - 145)/(48(16s^2 - 1)) > 0$ and $\frac{8}{5} \le q_* \le 2$ for all $s \ge 1$. To prove optimality, evaluate $H - q_* \Eback$ inside $A$ and $C$ (while $B, D$ contribute $0$):
\begin{itemize}[nosep]
  \item \emph{Case $b \le 3d/8$:} Inside $C$, Step~1 ($H_C \le 2\Eback^C$) and $q_* \ge 8/5$ give internal score at most $(1 - q_*/2)H_C \le \frac{1}{5}H_C \le \frac{1}{5}dz$ (counting each crossing hole in $C$ at its endpoint in the $z$-set, which has missing degree $d$). Since $b \le 3d/8$, we have $d - 2b \ge d/4 > d/5$, so the external loss $-(d - 2b)z$ covers $C$ completely. Inside $A$, the placement differs from $b = 0$ in $b$ vertices; moving one vertex gains at most $d$ crossing holes and saves at most $d$ backward arcs (value $(1 + q_*)d \le 3d$), so the $A$-cell gain is at most $3db \le sb$, covered by the external loss $-sb$.
  \item \emph{Case $b \ge 3d/8$:} By Step~2 ($H_A \le 2\Eback^A$) and Step~1 ($H_C \le 2\Eback^C$), together with $H_A, H_C \le \gamma(J_s) = sd/2$ and $q_* \ge 8/5$, the two internal scores together are at most $2(1 - q_*/2)(sd/2) \le sd/5$. Subtracting the external loss $sb \ge \frac{3}{8}sd$ yields at most $-\frac{7}{40}sd$. By contrast, the $b = z = 0$ baseline internal score satisfies
  \[
    H_0 - q_* g \;\ge\; H_0 - 2g = -\frac{2(g - d)}{3} = -\frac{2d(s - 4)}{15} > -\frac{7}{40}sd
  \]
  for all $s \ge 4$.
\end{itemize}
Hence no singleton-middle anchored partition of $J_{4s}$ achieves positive score at price $q_*$, proving $Q_1(J_{4s}) = q_*$.
\end{proof}

An independent cardinality dynamic program (\texttt{verify/verify\_\allowbreak iterated\_\allowbreak obstruction.py}) maximizes $q_{\mathrm{den}} H - q_{\mathrm{num}}\Eback$ directly over right-side occupancies, confirming exact maximum residual $0$ for $J_4, J_{16}, J_{64}, J_{256}$.

\subsection{Peng--Wu's 28-vertex simultaneous obstruction and clone blow-up}

\begin{proof}[Proof of Theorem~\ref{thm:main-obstruction}(b)]
Let $\Gamma_{28}$ be the $7$-vertex triangle-free oriented template with outgoing bit masks $(120, 113, 98, 68, 8, 16, 32)$ on vertices $0, \dots, 6$ (i.e., $i \to j$ iff $j = i - 1$ or $j \ge i + 3$), and let $G_{28}$ be the $28$-vertex transitive-tournament blow-up of $\Gamma_{28}$ with cell weights $(2, 4, 5, 6, 5, 4, 2)$ constructed by Peng and Wu~\cite{PW2026reed}. Direct exhaustive evaluation over all vertex cuts in \texttt{verify/verify\_cuts\_and\_families.py} confirms $Q_1(G_{28}) = Q_2(G_{28}) = 83/42 < 2$ and $\gamma(G_{28}) = 93$; exact subset recursion confirms $\beta(G_{28}) = 38$, attained by the $3$-label whole-cell partition $(1, 1, 0, 2, 1, 1, 2)$ which crosses all $93$ holes with $38$ backward arcs.

For the universal infimum identity, fix any strongly connected triangle-free template $\Gamma$ and any $q > Q_2(\Gamma)$. By finiteness, every proper binary labeling of $\Gamma$ satisfies $q\Eback - H \ge \delta > 0$. Substitute transitive tournaments $T_m$ of size $m$ at every vertex of $\Gamma$, forming $\Gamma[T_m]$. For any proper binary cut of $\Gamma[T_m]$, internal costs $q\Eback - H$ are nonnegative (each $T_m$ has no holes), while taking a uniform independent representative per cell shows that the external cost equals $m^2$ times the mean cost on $\Gamma$, which is strictly positive since any nonconstant labeling has a positive probability of a nonconstant transversal. Thus $Q_2(\Gamma[T_m]) = Q_2(\Gamma)$.

Now take any singleton-middle anchored partition $(L, \{v\}, R)$ of $\Gamma[T_m]$, and merge the pivot $v$ into $L$. This drops at most $m|V(\Gamma)|$ crossing holes without increasing $\Eback$. Moreover, because $\Gamma$ is strongly connected, $v$ has at least one in-neighbor cell forced into $L$ and at least one out-neighbor cell forced into $R$, so \emph{every} transversal of the resulting binary cut is nonconstant and incurs cost at least $\delta$. Thus the original anchored score $H - q\Eback$ is at most $m|V(\Gamma)| - m^2\delta < 0$ for sufficiently large $m$, giving $Q_1(\Gamma[T_m]) < q$. Since every non-strong graph has $Q_2 = +\infty$, taking the infimum over all graphs of order at least $2$ yields $\inf \max(Q_1, Q_2) = \inf Q_2$. The lower bound $3/2$ is Theorem~\ref{thm:main-binary-cut}, and the upper bound $\sqrt{18/(3 + \sqrt{3})} \approx 1.95035$ is the reciprocal of Peng and Wu's five-clique binary-cut supremum~\cite{PW2026reed}.
\end{proof}

\subsection{Explicit extremal families and small-order census}

Table~\ref{tab:extremal-families} summarizes exact rational $Q_1$, $Q_2$, $\calQ$, and $\sum_p U_p$ values across standard extremal families (verified by \texttt{verify/verify\_cuts\_and\_families.py}). Exhaustive evaluation across all $6{,}940$ nonempty isomorphism classes of orders $2 \le n \le 6$ ($6{,}941$ classes including order $1$, cross-checking a compiled C Gray-code evaluator against brute-force Python enumeration) gives minimum $(Q_1, Q_2)$ equal to $(\infty, \infty)$ for $n \in \{2, 3\}$, $(2, 2)$ for $n = 4$, $(3, 3)$ for $n = 5$, and $(5/2, 2)$ for $n = 6$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Explicit triangle-free oriented graph & $Q_1$ & $Q_2$ & $\calQ$ & $\sum_p U_p$ \\
\midrule
$\vec{C}_4[\overline{K}_4]$ (four independent cells of $4$) & $35/16$ & $2$ & $256$ & $448$ \\
$\vec{C}_4[T_4]$ (four transitive cells of $4$) & $2$ & $2$ & $256$ & $256$ \\
$\vec{C}_5[\overline{K}_4]$ (five independent cells of $4$) & $73/16$ & $17/4$ & $0$ & $1640$ \\
Circulant $n = 13$, steps $\{1, 2, 3, 4\}$ & $12/5$ & $11/5$ & $104$ & $208$ \\
$J_{16} = \vec{C}_4[\vec{C}_4]$ & $30/17$ & $2$ & $272$ & $304$ \\
$\vec{C}_4[\vec{C}_5]$ & $49/26$ & $2$ & $500$ & $680$ \\
Peng--Wu $24$-vertex binary obstruction $G_{24}$~\cite{PW2026reed} & $73/36$ & $71/36$ & $810$ & $972$ \\
Peng--Wu $28$-vertex simultaneous obstruction $G_{28}$~\cite{PW2026reed} & $83/42$ & $83/42$ & $7664/7$ & $1262$ \\
\bottomrule
\end{tabular}
\caption{Exact anchored-cut ratio $Q_1$, binary-cut ratio $Q_2$, and path statistics on explicit extremal and obstruction families (\texttt{verify\_cuts\_and\_families.py}).}
\label{tab:extremal-families}
\end{table}

\section{Lean~4.37.0 Formalization and Reproducible Verification Scope}
\label{sec:lean}

To maintain a transparent distinction between kernel-verified theorems, standalone challenge stubs, and standalone numerical proofs, we record the exact scope of each artifact in the companion repository:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]\sloppy
  \item \textbf{End-to-end Lean~4.37.0 proof library (\texttt{lean/}):} The seven default build files (\texttt{Basic.lean}, \texttt{TwoThirds\allowbreak Proof.lean}, \texttt{Weighted\allowbreak Corollary.lean}, and \texttt{AlgebraAnd\allowbreak Obstruction.lean} under \texttt{Css\allowbreak Feedback/}, together with \texttt{Css\allowbreak Feedback.lean}, \texttt{Palomar\allowbreak Solution.lean}, and \texttt{Audit.lean}) pass the full five-gate Lean audit (\texttt{lean/\allowbreak verify\_all.sh}): \texttt{module} headers on every \texttt{.lean} file, \texttt{lake build --wfail} with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_\allowbreak decide}, and zero warnings, independent \texttt{leanchecker -v} kernel replay of all $7$ built modules, strictly standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) across $50$ audited declarations in \texttt{Audit.lean} ($27$ core $+$ $23$ term-mode wrappers) and full reachable \texttt{Axiom\allowbreak Sweep.lean}, and kernel-level statement comparison (\texttt{Kernel\allowbreak Compare.lean}) with $0$ mismatches. Specifically, this library proves \emph{end-to-end}:
  \begin{itemize}[nosep]\sloppy
    \item \textbf{Theorem~\ref{thm:main-binary-cut}} (\texttt{exists\_\allowbreak two\_thirds\_\allowbreak binary\_cut}) and \textbf{Theorem~\ref{thm:main-two-thirds}} (\texttt{css\_two\_thirds}) for any finite vertex type \texttt{[Fintype V] [DecidableEq V]};
    \item the exact topological-sort equivalence \texttt{beta\_eq\_\allowbreak minFeedbackArcSet} between minimum backward arcs and minimum feedback arc set size, and double-counting of unordered holes;
    \item the integer product-weighted $2/3$ corollary (\texttt{css\_two\_thirds\_\allowbreak weighted}); and
    \item in \texttt{AlgebraAndObstruction.lean}, scalar rational identities for the empty-triple bound, Jaccard bound, the rational sequence \texttt{Q1Iterated} (closed form, finite values, limit $79/48$, and scalar case inequalities), and scalar algebraic identities from the earlier $40/61$ parameterization.
  \end{itemize}
  \textbf{Explicit exclusions from Lean:} Proposition~\ref{prop:hand-below-two-thirds} ($8000/12001$), Theorem~\ref{thm:main-16-25} ($16/25$ directional square, transfer, subdivision certificate, and real-weight continuity), Theorem~\ref{thm:main-seven-cell} ($1/2$ upper bound for $\le 7$-cell templates), and the graph-level identification of \texttt{Q1Iterated} with $Q_1(J_{4s})$ in Theorem~\ref{thm:main-obstruction} are \emph{not} formalized in Lean.
  \item \textbf{Standalone challenge stub (\texttt{PalomarChallenge.lean}):} A Mathlib-only interface file declaring the $14$ definitions and $23$ theorem statements with $23$ intentional \texttt{sorry} placeholders by design; it is excluded from the default proof import chain and matched verbatim in pure term-mode (zero \texttt{by}, zero \texttt{sorry}, zero \texttt{private}) by \texttt{PalomarSolution.lean}. No public registry submission or external comparator execution is claimed by the local check.
  \item \textbf{Standalone exact-arithmetic verifiers (\texttt{verify/*.py}):}
  \begin{itemize}[nosep]\sloppy
    \item \texttt{verify\_\allowbreak 16\_25\_\allowbreak certificate.py}: exact-integer (\texttt{int64\_t}, \texttt{-ftrapv}, zero floating-point) certification of~\eqref{eq:one-arc-16-25} ($113{,}225$ nodes, depth $26$) and~\eqref{eq:empty-16-25} ($113{,}047{,}553$ nodes, depth $68$) with table SHA-256 check;
    \item \texttt{verify\_\allowbreak seven\_cell\_\allowbreak half.py}: exact-integer certification of Theorem~\ref{thm:main-seven-cell} across all $14$ reduced templates, $56{,}904$ cones, and $58{,}620$ nodes, verified from scratch in pure Python arbitrary-precision integers;
    \item \texttt{verify\_\allowbreak iterated\_\allowbreak obstruction.py}, \texttt{verify\_\allowbreak cuts\_and\_\allowbreak families.py}, and \texttt{verify\_\allowbreak finite\_\allowbreak graphs.py}: exact cardinality DP on $J_4, J_{16}, J_{64}, J_{256}$, exact Gray-code and brute-force cut evaluation across all $6{,}941$ classes ($n \le 6$) and Table~\ref{tab:extremal-families} (including $G_{28}$), and exact rational replay of all three schemes ($2/3$, $8000/12001$, $16/25$).
  \end{itemize}
\end{enumerate}

All verification checks (the five Python/C++17 verifiers, \texttt{lean/formalization.yaml} schema validation, a clean-room temporary-directory LaTeX compilation test, and the Lean~4.37.0 audit in \texttt{lean/verify\_all.sh}) are executed reproducibly by \texttt{verify\_all.sh}.

\section*{Acknowledgments and Verification Provenance}
\addcontentsline{toc}{section}{Acknowledgments and Verification Provenance}

This research was directed by James Kurz as an independent researcher. AI systems contributed substantially to proof search, Lean~4.37.0 formalization, exact-integer certificate generation, and manuscript drafting. The author has not checked every line of every written proof by hand, and the manuscript has not yet undergone external human peer review. The author takes responsibility for the manuscript and repository. As detailed in Section~\ref{sec:lean}, Theorems~\ref{thm:main-two-thirds} and~\ref{thm:main-binary-cut}, the feedback-arc-set equivalence, the integer product-weighted $2/3$ corollary, and the scalar rational identities in \texttt{AlgebraAndObstruction.lean} are kernel-verified end-to-end in Lean~4.37.0 under strictly standard axioms; Proposition~\ref{prop:hand-below-two-thirds} is a computer-free proof checked on all $6{,}941$ nonempty classes through order $6$; Theorem~\ref{thm:main-16-25} is certified by a deterministic exact-integer (\texttt{int64\_t}, \texttt{-ftrapv}) subdivision verifier; Theorem~\ref{thm:main-seven-cell} is certified across all $14$ reduced templates in pure arbitrary-precision Python integers; and Theorem~\ref{thm:main-obstruction} is proved analytically and cross-checked by exact dynamic programming and exhaustive cut evaluation.

\end{document}